\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[hmargin=26mm,vmargin=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{154861}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\usepackage{bookmark}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\LL}{\mathcal L}
\newcommand{\dimH}{\dim_{\mathrm H}}
\newcommand{\du}{\overline{\dim}_{\mathrm B}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\e}{\mathrm e}
\numberwithin{equation}{section}
\newcommand{\A}{\mathcal A}
\newcommand{\G}{\mathcal G}
\newcommand{\HH}{\mathsf H}
\newcommand{\dd}{\mathsf D}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\iso}{\simeq}
\newcommand{\pr}{\operatorname{proj}}
\title{\vspace{-8mm}Rigidity of Cantor differences under separate changes of coordinates\\[3pt]
\large Recovering finite tables by entropy and prime valuations}
\author{\normalsize Sponsored by \textbf{Axel Hu}\\[2pt]
\small Research, writing and Lean formalization by OpenAI Codex}
\date{}
\hypersetup{pdfauthor={Axel Hu (sponsor), OpenAI Codex (research, writing and formalization)},pdftitle={Rigidity of Cantor differences under separate changes of coordinates}}
\begin{document}
\maketitle

\begin{abstract}
Consider two Cantor systems of equal total input dimension.
Can separate quasi-Lipschitz maps on the two inputs and their
difference match all three coordinates on one set of input pairs
of full upper box dimension on one side? If either system has a
repeated digit difference, this forces a common power of the bases
at which the difference tables agree up to relabelling. We allow
arbitrarily close cylinders, assuming no exact coincidences of
distinct difference words and natural difference entropy at most
the logarithm of the base. Conversely, agreement at a common
power gives one compact match attaining full Hausdorff dimension
for the pairs and all three projections.

For products from a fixed finite list of proper, aperiodic tables
onto their output alphabets, we determine the logarithmic loss of
common triples up to constant factors, uniformly even after
adjoining any common product. The answer
uses alphabet sizes and prime valuations of normalized counts
of solutions to systems of difference equalities. We derive
them from joint entropies by repeating posterior experiments on a
common rectangular array, factoring probability polynomials and
recovering the laws of rooted paths. The same invariants quantify
the cost of nonnegative tensor restrictions, sparse restrictions
and restrictions of bounded operator height, even with auxiliary
tensors of unrestricted size returned exactly.
\end{abstract}
{\small\setcounter{tocdepth}{1}\tableofcontents}

\section{Three changes of coordinates}\label{s:intro}

For a finite nonempty $A\subset\R$ and a real base $b>1$ put
\[
 K_b(A)=\left\{\sum_{i=1}^\infty b^{-i} a_i:a_i\in A\right\}.
\]
Two finite nonempty alphabets $U,V\subset\R$ define the table
$S(x,y)=x-y$ on $U\times V$ with output alphabet $D=U-V$.
Our geometric object is
\[
 \G_b(S)=\{(x,y,x-y): x\in K_b(U),\ y\in K_b(V)\}.
\]
Its third projection is $K_b(D)$. Its metric is bi-Lipschitz
equivalent to that on its input pairs. We use natural logarithms,
write $\HH$ for Shannon entropy and put
\[
 q_S=|U|,\quad v_S=|V|,\quad
 h_S=\HH(X-Y),\quad s_b(S)=\frac{\log(q_Sv_S)}{\log b},
\]
where $X,Y$ are independent and uniform on $U,V$.
Assume
\begin{equation}\label{eq:regular}
 h_S\le\log b,\qquad
 (d_i)_{i=1}^n\longmapsto\sum_{i=1}^n d_i b^{-i}
 \ \text{is injective on }D^n\text{ for all }n.
\end{equation}
Several cells giving the same digit $d$ count as one letter in
$D$. We call such a repetition a \emph{collision}. In particular
\eqref{eq:regular} does allow collisions. It also allows
$|D|>b$. A collision and an equality between different words in
$D^n$ have very different roles in this problem.

A match of subsets $E\subset\G_b(S)$ and
$E'\subset\G_{b'}(T)$ consists of bijections between their
respective coordinate projections whose product maps $E$ onto $E'$.
Thus the third map must send $x-y$ to the difference of the images
of $x,y$ on every pair retained. We call a bijection
\emph{quasi-Lipschitz} if it and its inverse are
$\alpha$-H\"older for each $0<\alpha<1$. All H\"older constants
may depend on the match and on the exponent. A table isomorphism
is a match of the whole finite graphs, with no metric condition.
The power $S^a$ uses the table separately at $a$ positions, with
one word as a label on each axis.

\begin{thm}[Rigidity and realization]\label{th:geo}
Suppose \eqref{eq:regular} holds for both systems, and
$s_b(S)=s_{b'}(T)=s$. The following are equivalent.
\begin{enumerate}
\item There is a quasi-Lipschitz match with $\du E=s$.
\item There is a quasi-Lipschitz match of compact sets with
$\dimH E=\dimH E'=s$. Each of the six projections has the
Hausdorff dimension of the corresponding whole projection.
\item If either table has a collision, there are positive integers
$a,c$ with
\[
                   b^a=(b')^c,\qquad S^a\iso T^c .
\]
If neither has a collision, it is enough and necessary that
$\log q_S/\log b=\log q_T/\log b'$ and
$\log v_S/\log b=\log v_T/\log b'$.
\end{enumerate}
If the test in 3 fails, there are $\alpha<1$ and $\eta>0$
depending only on the two systems such that every match
bi-H\"older of exponent $\alpha$ has
$\max(\du E,\du E')\le s-\eta$.

If the three entropy rates
\begin{equation}\label{eq:rates}
 \frac{1}{\log b}(\log q_S,\log v_S,h_S)
\end{equation}
agree with their counterparts, it suffices for necessity that the
maps be H\"older at every exponent below one in the forward
direction and $\du E'=s$. The uniform dimension gap for the
\emph{image} holds in this version too.
\end{thm}

For strongly separated digit systems on all three axes and in the
common-power case, the match given by 3 is bi-Lipschitz on the
entire graphs. For general systems we will use a single sequence
of selections on all three axes. The full dimension in 2 for the
output is $\min(1,\log |D|/\log b)$, which can exceed
$h_S/\log b$.

\paragraph{A test at base seven.}
Take $V=\{0,-1,-2\}$ in both systems and
\[
                U=\{0,1,4\},\qquad U'=\{0,2,4\}.
\]
The two output digit sets are $\{0,\ldots,6\}$, with five
multiplicities one and two multiplicities two. The three marginal
probability lists agree up to permutation, even at every symbolic
power. Both output sets are the unit interval. Join two row
letters when they can give the same output for some choices of
columns. The first graph has component sizes $2,1$ and the second
is connected. At the same base it suffices to test one copy, as
we show in Section~\ref{s:arithmetic}. Thus even a forward match
as in the theorem loses dimension in the image. In fact all
three integer matrix flattenings of either table tensor have only
ones as nonzero Smith entries. In each flattening the rows have
disjoint nonempty supports of unit entries. These statements
persist under taking powers. Section~\ref{s:seven} gives an
explicit loss while dropping control of one of the inputs.

\paragraph{Context.}
For a single coordinate, Guo, Li and Wang \cite{GLW} give
quasi-Lipschitz equivalent subsets of full dimension in any two
Ahlfors--David regular sets of the same positive dimension. There
are rigidity results for stronger hypotheses on individual sets,
including positive-measure pieces and Lipschitz embeddings
\cite{LM,RX}. Here the exponent may approach one without ever
reaching it, and even full upper box dimension on a subsequence
suffices. The obstruction comes from using the three matches
\emph{together}. Section~\ref{s:examples} constructs examples
at bases $2^{48},3^{48}$ and, more generally, at arbitrarily
many pairwise incommensurable bases. The three dimensions and
the rates \eqref{eq:rates} agree throughout each family.

Our proof separates the question of reading addresses in the
line from a finite reconstruction problem. For general overlaps
in \eqref{eq:regular} we use the real entropy-rate dimension
formula \cite{Entropy,KK}. The use of this input is confined to
Section~\ref{s:line}. At strong separation, or for nonoverlapping
integer grids including the base-seven example, the proof can be
read without it.

The other motivation comes from arithmetic tensor comparison
\cite{ATG,SAC,Curve}. We ask what information survives when a
change of coordinates costs little simultaneously at the finite
and infinite places. In our setting it is possible to identify an
entire space of obstructions. The valuations arise from counts
of solutions to finite systems, even when no divisibility
obstruction is present in a single matrix flattening. To obtain
them we first recover the space spanned by a family of real
entropies. We never apply a valuation to a real entropy.

\section{The finite classification}\label{s:finite}

We use a finite list $\A=(A_1,\ldots,A_k)$ of finite tables.
A table $A:U\times V\to D$ is onto and \emph{proper}, meaning
that all entries in any one row or any one column are distinct.
It is described up to output relabelling by the relation
\[
 R_A(x,x';y,y')=[A(x,y)=A(x',y')].
\]
Each pair $y,y'$ defines a partial bijection on $U$ by this
formula, with inverse given by $y',y$. We require that no word
in these partial bijections has a cycle of length greater than
one. We impose the same condition with $U,V$ exchanged.
Call this the \emph{aperiodicity condition}. It holds for
differences in a torsion-free abelian group, since every word
acts by partial translation. It holds also for tables strictly
increasing in each variable on finite chains, since each partial
bijection preserves order. Both requirements are inherited by
products.

The graph of a table is its set of $e_A=q_Av_A$ triples.
Use the uniform law on these triples, with marginal entropies
$\log q_A,\log v_A,h_A$. A test $F$ has finitely many variables
of each of two sorts, and a list of constraints
$R(x,x';y,y')$ allowing repetitions. Its row graph joins $x,x'$
for each constraint, and likewise for the column graph. Let
$a(F),c(F)$ be the numbers of components, including isolated
vertices. Set
\begin{equation}\label{eq:J}
 H_F(A)=\#\{\text{assignments satisfying } F\text{ in }A\},
 \qquad
 J_F(A)=\frac{H_F(A)}{q_A^{a(F)}v_A^{c(F)}}.
\end{equation}
Both functions are multiplicative on products. The assignments
constant on each component show $J_F\ge 1$. The injective table
$I_{i,j}$ with $i$ rows, $j$ columns and $ij$ different outputs
has $J_F=1$ for all $F$. For the base-seven tables in Section~1
take $R(x,x_i;y_i,y'_i)$ for $i=1,2$, sharing just $x$.
The single-constraint counts at fixed $x$ are $(5,5,3)$ and
$(4,5,4)$ in the order $U,U'$. Summing their squares gives
$J_F=59/27$ and $57/27$, respectively. Write
\begin{align}
 L &= \operatorname{span}_{\R}
 \{(\ord_p J_F(A_i))_{i=1}^k : F\text{ a test},\ p\text{ prime}\},
 \label{eq:L}\\
 W &= L^\perp\cap(\log q)^\perp\cap(\log v)^\perp,\qquad
 B=\begin{pmatrix}\log q\\ \log v\\ h\end{pmatrix}.
 \label{eq:W}
\end{align}
Here each row is indexed by the list, and
$\ord_p p=1$. For $u,w\in\N^k$ with $0\in\N$ put
$S=\prod_i A_i^{u_i}$, $T=\prod_i A_i^{w_i}$,
$z=u-w$, $n=\|u\|_1+\|w\|_1$. The order of the letters in
either product is arbitrary. Let $P=P(S,T)$ be the largest
number of common triples after a partial bijection on each axis,
and
\[
                \Delta(S,T)=\log(e_S e_T/P^2).
\]
Throughout, a match must use a \emph{single} partial bijection
on each axis for all triples counted.

Choose an integer matrix $D_0$ whose rows are a basis of
$L$ selected from \eqref{eq:L}, possibly with no rows.
The following seminorm is equivalent to distance from $W$,
with constants depending on the list and the choice of basis.
\begin{equation}\label{eq:Psi}
     \Psi(z)= |z\cdot\log q|+|z\cdot\log v|+\|D_0z\|_1.
\end{equation}

\begin{thm}[Loss of common triples]\label{th:finite}
For the finite list above, $W\subseteq\ker B$, and there exist
constants $c,C>0$ such that for every pair of products
\begin{equation}\label{eq:finite}
                  c\Psi(z)\le\Delta(S,T)\le C\Psi(z).
\end{equation}
If $D_0z=0$ then $\Delta(S,T)=\Psi(z)$ exactly.
The upper bound can be attained on a match of two input
rectangles. On either side each coordinate projection of the
matched graph has relative size at least $\exp(-C\Psi(z))$ in the
corresponding alphabet, using the actual set of outputs for the
third coordinate. A matrix $D_0$ and valid positive rational
constants can be found by a terminating procedure.
\end{thm}

In particular if $u/t\to s$, $w/t\to s'$ as $t\to\infty$,
the two products admit a match retaining a fraction $\exp(-o(t))$
on both sides precisely when $s-s'\in W$. The rates may be real.
The absence of an additive error in \eqref{eq:finite} matters
even when most letters on the two sides agree. Adjoining any
common product from the list, of any length, cannot reduce
the loss by more than a bounded factor.

\begin{thm}[Costs]\label{th:price}
Consider the zero-one graph tensors of $S,T$. Allow $r$ copies
in direct sum of the source, and an arbitrary nonzero tensor
as catalyst, returned unchanged. Charge $\log r$ and, depending
on the model, one of the following additional costs.
\begin{enumerate}
\item For nonnegative restrictions or their Euclidean closure,
with nonnegative catalyst, charge zero.
\item For linear restrictions over any field, charge the sum over
the three matrices of the logarithm of the largest column support
size in the matrix.
\item Over a number field charge the sum of the logarithms of the
operator heights defined in Section~\ref{s:prices}.
\end{enumerate}
If $D_+$ is the cost of any conversion from $S$ to $T$ and $D_-$
the cost of any reverse conversion, then
\begin{equation}\label{eq:price}
  D_++D_-\ge c_1\dist(z,W),\qquad
  D_++\|Bz\|\ge c_1\dist(z,W).
\end{equation}
In each model there are conversions without catalysts with
$D_++D_-\le C_1(1+\dist(z,W))$. The constants depend only on
$\A$. On this list the logarithms of spectral points for
nonnegative border restriction span $W^\perp$.
\end{thm}

Each catalyst and field may depend on the instance. There is no
claim here about unrestricted signed conversions at zero matrix
cost. The proof of \eqref{eq:price} will first give the
zero-rate classification and then remove common directions by
tensoring with an auxiliary conversion in the opposite direction.

\subsection*{Organization of the reconstruction}
A density argument gives simultaneous matches on whole
rectangles of any fixed size. We can therefore resample the two
endpoints of a cell conditional on its output, even repeatedly in
different orders. We use the entropies of selected observations
from these experiments, with a separate noise parameter for
each copy of each observation. Our main identity is
\begin{equation}\label{eq:mainspan}
       L=\operatorname{span}_{\R}\{U_E:E\text{ an experiment}\},
\end{equation}
where $U_E$ is its entropy row after subtracting the cost of
the public inputs.

Here is the main difficulty. The observations can identify
independent factors without identifying which factors belong
to the same table. Reading a single component or just the
multiset of component sizes would also lose the incidence
between rows and columns. We show that each irreducible
probability factor gives a true direct coordinate by comparing
second derivatives of noise kernels. We then run a path from
a hidden initial letter against public letters. A signed
correction and a requirement that idle coordinates stay fixed
recover the \emph{joint} law of the rooted components. This
gives an additive score for each factor, with sum
$\ord_p J_F$. This already gives a
quadratic estimate with denominator $n$.

To remove that denominator we use one larger common array
for many experiments. Only perturbations involving at most
one row and one column can enter to first order. A covariance
estimate propagates this statement through every posterior
operation. We prove that the valuation scores annihilate
all these first variations simultaneously, and give a finite
Taylor cutoff for finding the required linear combinations.
This is the additional step from a rate theorem to the
uniform linear lower bound.

\section{A common rectangular array}\label{s:grid}

For a product of tables, the reference input pair consists of
independent uniform words. For a single table this is just one
uniform row and one uniform column. All experiments below have
finite size fixed independently of product length. We start by
giving two ways to enter the problem.

\begin{lem}[From information to partial bijections]\label{lem:information}
Suppose $e_S,e_T\le\exp(O(t))$ and there is a coupling of graph
triples such that on each side the divergence from the uniform
edge law is $o(t)$. Suppose also that on each axis the conditional
entropy of the word on either side given the corresponding word
on the other side is $o(t)$. Then $\Delta=o(t)$.
\end{lem}

\begin{proof}
For a density relative to a probability the expected negative
part of the log density under the new law is at most $1/\e$.
Keep a set of probability $1-o(1)$ on which both upper log
densities and the six conditional self-informations are at most
$o(t)$, by Markov's inequality with a slowly vanishing relative
cutoff. On each axis the bipartite graph of pairs retained has
both degrees at most $\exp(o(t))$, by summing the conditional
probabilities at a vertex. Greedily edge-colour each of the
three graphs with at most twice its maximum degree. Freeze a
triple of colours retaining mass $\exp(-o(t))$. Each colour
is a partial bijection. The bound on either edge density now
gives at least $e_S\exp(-o(t))$ and $e_T\exp(-o(t))$ common
triples.
\end{proof}

For the second step, use any $P$ matching triples and write
$\Delta$ for the loss with this $P$. Regard them as a bipartite
graph between the two input alphabets of $S$. Draw $a$ independent
rows and $c$ independent columns with replacement. The probability
that all $ac$ pairs are edges is at least $(P/e_S)^{ac}$.
Indeed, average the $c$-th power of the fraction of common
neighbours of the rows, use Jensen, and then apply Jensen to
the $a$-th power of the fraction of neighbours of a column.
Condition on this event. The two arrays of inputs correspond
bijectively, since the condition is the same on the two sides
and each axis uses one partial bijection. In particular, each
array has the uniform law on its successful subset. Its
divergence from the unconditioned law is at most $ac\Delta$
on either side.

\begin{lem}[Repeated posterior sampling]\label{lem:posterior}
Start with this conditioned array. In any copy of it, retain
any fixed list of input vertices and cell outputs, and draw
a new array from its conditional law given this list. Old
copies may be kept, and each draw uses fresh randomness.
For any fixed sequence of $j$ such draws the whole record,
projected to either side, has divergence at most
$(j+1)ac\Delta$ from the same experiment starting from the
unconditioned array and using its conditional laws. Any fixed
list of input and cell observations in the true record has
identical entropy on the two sides.
\end{lem}

\begin{proof}
Every retained list is equivalent on the two sides, entry by
entry. We can sample the matched arrays jointly, with the
prescribed conditional law on each side. The marginal of each
new copy is the initial conditioned array law. By the chain
rule for relative entropy, adding this copy costs the expected
conditional divergence given the list. This is at most the
original array divergence, by the chain rule for one array.
The record on one side determines the record on the other.
Crucially the update uses only the stated list from the chosen
copy. It does not condition on the rest of the history.
\end{proof}

An experiment $E$ below uses $m$ public rows and $m$ public
columns in an array which may have additional private vertices.
Its observations consist only of specified readings, all
transported by the same matching. For this experiment let $H_E(A)$ denote their
joint entropy in the reference experiment on one table, and put
\[
                     U_E(A)=H_E(A)-m\log e_A.
\]
On products, the reference experiment acts independently in
each position, even at a draw conditional on a whole list.
Thus both $H_E$ and $U_E$ are additive under products.

\begin{lem}\label{lem:transfer}
For every fixed experiment as above there is an effectively
bounded constant $c_E$ such that
\[
                  |z\cdot U_E|\le c_E\sqrt{n\Delta}.
\]
\end{lem}

\begin{proof}
For a law $\sigma$ of divergence $d$ from a product reference
$\prod_{i=1}^l p_i$, suppose the self-informations on the
positive supports of all $p_i$ are at most $K$. Then
\begin{equation}\label{eq:KL}
 \left|\HH(\sigma)-\sum_i\HH(p_i)\right|
   \le d+ K\sqrt{ld/2}.
\end{equation}
Indeed the sum of the marginal divergences is at most $d$.
Bound the change of cross-entropy by the sum of the marginal
total variations times $K$, and apply Pinsker and Cauchy--Schwarz.
Apply \eqref{eq:KL} to the two true observation laws using
Lemma~\ref{lem:posterior} and data processing. There are only
finitely many reference letter laws for this fixed experiment.
The two entropies agree. Finally
$|\log(e_S/e_T)|\le\Delta\le n\max_i\log e_{A_i}$, which
absorbs the linear errors. All reference probabilities are
rational and can be enumerated.
\end{proof}

\subsection{The experiments that will be used}\label{s:experiments}

Let $M=\max(2,\max_i q_{A_i},\max_i v_{A_i})$, and put
$R_0=10M^5$. The same parameters are used for every table.
For the description work first on one table $A$.
On $U$ join two letters when they can give the same output
with some two columns, including equal columns. Call the
connected components \emph{row components}, and define column
components in the other direction. The posterior of a pair
given its output is uniform on the fibre, and stays within
the original row and column components. A posterior step
draws this pair again. The following records will be called
\emph{slots}. We will observe noisy copies of the slots.
\begin{enumerate}
\item Record every public row and column letter as a slot.
At each public cell take a separate posterior step from
the original array and record both answers. Each answer is
associated to the corresponding original vertex.
\item For each ordered list of distinct public column indices
of length at most $R_0$, start with a fresh hidden row.
Walk in the specified order. At a step use the current row
and the original column, take a posterior step and carry
the new row to the next step. Record the returned column
letter and the column letters from $M$ further independent
draws from the same posterior before continuing. These
slots are associated to the original column. Use separate
walks for all lists, and repeat with the roles exchanged.
\item To each slot attach $l\ge1$ independent arms of positive
integer lengths, with every length individually selectable.
Read only the last letter on each arm, in order. One step
of a row arm starts at the given row letter $x$, draws $M$
independent uniform columns and forms the $M$ outputs in that
row. Draw a new row according to its posterior given these
outputs. Denote its transition kernel by $K$. A column arm
uses the transposed construction.
\end{enumerate}
In the reference law the different walks are independent
given the original public letters. Arms are independent given
the slots. These are experiments of Lemma~\ref{lem:posterior}.
For the first two operations retain all vertices except the
pair being updated, and retain its output. Start a walk by
keeping only the public vertices. Extra replies branch at
the same cell. The next unused public vertex is still the
original one. For an arm, first keep just the vertex giving
the slot, and then keep the $M$ outputs in the refreshed
array for the posterior draw. Repeat from the new vertex.
We may enlarge the initial array by any fixed number of
private rows and columns. No public index is used twice
within a walk. This restriction will matter for independence
of the current input from the hidden state.

\begin{lem}[Kernels and slots]\label{lem:slots}
Each arm kernel is symmetric stochastic, positive definite,
with the preceding connected components. Conditional on
the components of all public vertices, every slot is uniform
within the component of its associated vertex. The conditional
matrix from a public letter to any of its associated answer
slots has in each row its unique maximum at that letter.
\end{lem}

\begin{proof}
Distinct rows cannot have the same set of outputs on a whole
column component $V_0$. Otherwise sending a column to the
unique column with matching output in the other row would
give a fixed-point-free permutation of $V_0$, contrary to
aperiodicity and properness. The same applies to all columns
together. In the channel $x\mapsto$ the tuple of $M$ outputs,
each row has a tuple possible only in that row, by displaying
its entire set of outputs. The channel has full row rank.
The forward channel followed by its uniform-prior posterior
is its Gram matrix with a strictly positive diagonal weight
on the possible tuples, proving positive definiteness and
symmetry. A shared tuple is possible precisely when there
is a shared output, by repeating one entry.

Condition now on the public components. Every public letter
is independent and uniform within its component. At a public
cell resampling preserves this product law, since its output
already fixes both components. On a walk the hidden letter
is uniform before the step and independent of unused letters,
by the same argument with its own component unconditioned.
This proves the slot marginal assertion, including for extra
replies. For a given original row $x$, a proposed answer
$x'\ne x$ is possible only for columns whose output with $x$
is shared with $x'$. Whenever possible it has the same
posterior weight as the answer $x$. At least one column
is missed by the preceding distinct-set argument, whether
we use an entire component or the whole column set.
This gives the unique maximum, and the column proof is
identical.
\end{proof}

\section{Factoring the entropies}\label{s:polys}

Fix $m,l$ and the slots. Use the spectra of the two arm
kernels of \emph{all} tables in the list. Write each spectral
decomposition as
\[
      K^r=J+\sum_{\lambda}\lambda^r P_\lambda ,
\]
where $J$ averages on each component and $0<\lambda<1$
ranges over a common finite set. Missing projections are
zero. Choose positive integers $d_\lambda$ such that
\begin{equation}\label{eq:grade}
 \prod_\lambda\lambda^{a_\lambda}
   =\prod_\lambda\lambda^{b_\lambda}
 \quad\Longrightarrow\quad
 \sum_\lambda a_\lambda d_\lambda
   =\sum_\lambda b_\lambda d_\lambda
\end{equation}
for all nonnegative integer exponents. The real vector
$(-\log\lambda)_\lambda$ belongs to the rational linear
space cut out by these relations, so approximate in this
space by a positive rational vector and clear denominators.
Set
\[
       K(t)=J+\sum_{\lambda} t^{d_\lambda}P_\lambda,\qquad
       K(t)K(s)=K(ts).
\]
We use this notation only for the polynomial interpolation.
It has $K(1)=I$, $K(0)=J$ and need not be a positive matrix
at intermediate values. Put $d_*=\max(\{1\}\cup\{d_\lambda\})$.

Take a configuration of public components and a choice of
every arm endpoint in its prescribed component. Write $L_j$
for the hidden letter at slot $j$, $b_j$ for its component size,
and $u_{ji}$ for the $i$-th endpoint there. With all variables
distinct form
\begin{equation}\label{eq:poly}
 P(\mathbf t)=\E\prod_{j,i} C^j_{L_j,u_{ji}}(t_{ji}),\qquad
 C^j_{x,u}(t)=b_j K_j(t)_{xu}.
\end{equation}
The expectation is conditional on the component configuration.
The constant coefficient of $P$ is one. Multiply it by
\[
             c_P=\Prb(\text{configuration})\prod_j b_j^{-l}
\]
to obtain the interpolated probability of this observation.
Every public vertex has at least one endpoint revealing its
component, so an observation never belongs to two configurations.
Identical polynomials in this enumeration are counted separately.
The weights $c_P$ sum to one. Sampling by these weights amounts
to sampling the public components and then choosing the endpoints
independently and uniformly within them.

\begin{lem}[Reading one factor]\label{lem:logs}
Let $\xi\in\R^k$ be orthogonal to every $U_E$. For each fixed
$m,l$ and each nonconstant irreducible complex polynomial $F$
normalized to have constant coefficient one, we have
\begin{equation}\label{eq:factor}
            \sum_{A\in\A}\xi_A
              \sum_{P\ {\rm for}\ A} c_P\,\ord_F P=0 .
\end{equation}
Here and below the sum over $\A$ is a sum over its positions.
\end{lem}

\begin{proof}
First replace each $\lambda^r$ by an independent variable
for that eigenvalue and that arm. Near zero, every indexed
probability has positive constant term $c_P$. Its entropy
contribution is analytic with a convergent power series.
The linear combination of entropies with weights $\xi$
is constant for all sufficiently large integer choices of
the arm lengths. The same holds as a germ after the
polynomial substitution in \eqref{eq:poly}.

Indeed, fix the other arm lengths sufficiently large and
subtract the constant. For one arm group the resulting
series as $\sum_\beta a_\beta\beta^r$, with bases $\beta$
the distinct products of eigenvalues including the empty
product. Only finitely many bases lie above any positive
threshold. The largest base with a nonzero coefficient, if
any, gives a contradiction on division by its $r$-th power
and letting $r\to\infty$, using absolute convergence at a
fixed large $r$ for domination. By \eqref{eq:grade} all
terms in one group go to the same power of the new variable.
This gives the claimed identity in that variable near
zero, uniformly on a small polydisc of remaining parameters.
Repeat one arm at a time.

After substitution, the terms involving $\log c_P$ are
polynomials. The remaining identity says that
$\sum_F B_F\log F$ is polynomial, where
\[
       B_F=\sum_A\xi_A\sum_{P\ {\rm for}\ A} c_P P\,\ord_F P .
\]
Use the branch of $\log F$ vanishing at zero. Restrict to
a generic line $\mathbf t=s\mathbf u$. The restrictions
of the distinct nonconstant factors are nonconstant,
square-free and pairwise coprime. To see this, take the
entries of $\mathbf u$ as indeterminates, invert $s$ and
use the automorphism $\mathbf u\mapsto s\mathbf u$ of the
Laurent polynomial ring. Each transformed factor is
irreducible there, has constant term one as a polynomial
in $s$, and depends on $s$. Gauss's lemma and separability
in characteristic zero give the assertions over
$\mathbb C(\mathbf u)$, which persist generically by the
resultant criterion. Continue along a loop around one root
of a chosen factor, avoiding all other roots. The change
is $2\pi\mathrm i B_F(s\mathbf u)$ and must vanish. In
particular $B_F(0)=0$, which is \eqref{eq:factor}.
\end{proof}

This calculation gives multiplicity-weighted averages of
\emph{any} score assigned to a single factor. The score may
use the variable positions and the known design of the
experiment. It must not use the names or values of the
endpoints, the components or the other factors of the
polynomial in which the factor was found.

\section{Why polynomial factors are Cartesian coordinates}\label{s:corner}

Call an endpoint array rich if every letter in every slot's
component occurs there at least three times. Fix such an array
and write $P=\prod_f F_f$, listing factors with multiplicity.
We show that the joint hidden law in \eqref{eq:poly} splits
as a product over $f$, and that the individual projected law
can be decoded from $F_f$ alone.

\subsection{One slot}
Suppress the slot index, and write $b$ for its size.
Restricting variables means setting all others to zero.
One arm alone gives the constant one, since $L$ is uniform.
Two distinct arms $i,k$ give
$C_{u_i,u_k}(t_i t_k)$ by symmetry and the semigroup law.
The restriction of a single factor must therefore be
$F^f_{ik}(t_i t_k)$ with $F^f_{ik}(0)=1$, because
$1-\alpha t_i t_k$ is irreducible for $\alpha\ne0$.
In particular every one-arm restriction of each factor is one.

In the single-slot marginal set $t_i=1$. This pins $L=u_i$
and gives $\prod_{a\ne i} C_{u_i,u_a}(t_a)$. Each factor at
this specialization is a divisor with constant coefficient
one, so it splits as $\prod_{a\ne i} F^f_{ia}(t_a)$.
If $F^f_{ik}(1)\ne0$, setting $t_i=t_k=1$ in either order
now gives
\begin{equation}\label{eq:third}
                   F^f_{ia}=F^f_{ka}\quad(a\ne i,k).
\end{equation}
In particular this holds for any two occurrences of the same
letter, since $C_{uu}(1)=b$. The three occurrences allow
replacement of either position, including for an equal-letter
pair. Hence the polynomials depend only on the two letters.
Write them as $F^f_{uw}$, so that
\begin{equation}\label{eq:split}
                   bK(t)_{uw}=\prod_f F^f_{uw}(t).
\end{equation}
For each $f$ identify letters with equal rows of polynomials.
By \eqref{eq:third} and the nonvanishing diagonal we have
\[
             u_f=w_f\quad\Longleftrightarrow\quad
             F^f_{uw}(1)\ne0 ,
\]
where $u_f$ is the resulting class of $u$. Symmetry gives
dependence just on $u_f,w_f$. Together the classes separate
the letters by $K(1)=I$.

\begin{lem}[The fourth corner]\label{lem:corner}
The map $u\mapsto (u_f)_f$ is onto the product of its
individual coordinate ranges.
\end{lem}

\begin{proof}
Let $B_0=K'(1)$ on this component. Then
$K(\e^s)=\exp(sB_0)$. The matrix $B_0$ is symmetric with
row sums zero and kernel the constants, by its spectral
decomposition. Its graph of nonzero off-diagonal entries
is connected, since otherwise a component indicator would
give another kernel vector.

On an edge $u,w$ the left side of \eqref{eq:split} has a
simple zero at one. Thus exactly one coordinate $f$ changes.
For all other coordinates the diagonal entries of their
factors at $u,w$ coincide, so the diagonal entries for $f$
coincide as well, by taking the product. Connectivity makes
each diagonal value $F^f_{uu}(1)$ independent of $u$.
Differentiation gives
\[
                 (B_0)_{uw}=
                 \frac{(F^f_{uw})'(1)}{F^f_{uu}(1)}.
\]
In particular a single-coordinate change has the same
rate wherever its two ends exist.

Take edges $u,w$ and $w,v$ changing distinct coordinates
$f,g$, respectively. In $K(\e^s)_{uv}$ the coefficient of
$s^2$ is $(B_0)_{uw}(B_0)_{wv}$ by \eqref{eq:split}.
It is also $(B_0^2)_{uv}/2$. One intermediate vertex in the
matrix square contributes the displayed nonzero product.
The only other possible intermediate vertex changes $g$ first,
then $f$, since every edge changes only one coordinate and
the coordinates separate letters. This fourth vertex must
therefore exist and give the same contribution. No sign
condition on off-diagonal rates was used.

Successive changes of different coordinates can now be
interchanged along any path. Starting at any letter, move
all changes of a chosen coordinate to the front of a path
to a letter with the desired value of that coordinate.
The initial segment realizes this change alone. Repeat for
each coordinate to obtain every tuple.
\end{proof}

\subsection{All slots together}
Pinning one arm in a slot in the \emph{joint} polynomial
gives the product of the other single-arm terms in that
slot times the conditional polynomial on all other slots.
Consequently for a single factor its restriction with that
arm pinned splits as
\[
               \left(\prod_{a\ne i}F^f_{ia}(t_a)\right)
                          Q_{f,i}(\text{other slots}),
                 \qquad Q_{f,i}(0)=1 .
\]
This follows by unique factorization in disjoint variables,
with the first product already determined. If the letters
at $i,k$ have the same $f$-coordinate, pinning both and
cancelling $F^f_{ik}(1)$ shows $Q_{f,i}=Q_{f,k}$.

Choose one position in every slot, set its parameter to one
and all remaining parameters to zero. The value of $P$ is
$\prod_j b_j$ times the probability of the named hidden
tuple. The value of each factor depends only on the chosen
$f$-coordinates. By Lemma~\ref{lem:corner} all choices across
$f$ occur in the ambient product. Summing the factorized
array over this product gives a nonzero product of sums.
Normalizing each array by its sum therefore recovers its
actual marginal probability law, even though the original
factors could be complex. In particular the joint law is
the product of these marginal laws.

\begin{cor}\label{cor:decoded}
On rich arrays a single $F_f$ determines in each slot the
equivalence classes of positions having the same
$f$-coordinate, by pair evaluation at one. It determines
the full joint law on these classes by evaluating once per
tuple of classes and normalizing. This needs no knowledge of
the multiplicity with which a letter occurred.
\end{cor}

\section{Hidden paths and the joint law of roots}\label{s:roots}

Call the public configuration complete if each original row
and column component occurs at least $R_0$ times among the
corresponding public vertices. In this section first assume
completeness and richness. We reconstruct $J_F$ as a product
of positive rationals, each readable from just one irreducible
factor. In particular this will account for the frequencies of
different components, which were treated as fixed in the
polynomial factorization.

\subsection{Relations on the public array}

Write $U_i,V_j$ for the components assigned to the public
vertices. Denote the corresponding decoded sets for factor
$f$ by $U_i^f,V_j^f$. For each associated answer slot, label
its letters by those of its public vertex via the unique
maximum in Lemma~\ref{lem:slots}. This bijection is a product
of bijections recoverable factor by factor. In fact the
conditional matrix of the answer given the original is a
product of nonnegative stochastic matrices. The unique
maximizer on a product is obtained by a unique maximizer
in each factor. Since the full maximizing map is a bijection
and the sets are products, each of its factors is bijective.
This works also for slots from the extra draws on a walk.

The four slots at public cell $i,j$ now give, by taking the
support of their marginal law,
\begin{equation}\label{eq:Rsplit}
       R_A|_{U_i^2\times V_j^2}=\prod_f R^f_{ij}.
\end{equation}
Each factor relation has all loops $(a,a;b,b)$, is invariant
under simultaneous reversal and has at most one possible
fourth letter given three. To check this last assertion,
lift a pair of proposed solutions with loops on every other
coordinate. Also a step fixing one letter fixes the other,
by the same lifting. For fixed original letters, the possible
answers in the cell form a product and the posterior is the
product of the uniform laws there.

\subsection{A language attached to a hidden row}

For a fixed $f$ use all labels $(j,b,b')$, where
$b,b'\in V_j^f$. On each $U_i^f$ this label acts by the
partial bijection
\[
               a\longmapsto a'\quad
                 \text{if }R^f_{ij}(a,a';b,b').
\]
A label lifts to a pair of actual letters of $V_j$ by
fixing every other coordinate at an arbitrary common value.
By \eqref{eq:Rsplit} its action on $U_i$ changes only the
$f$-coordinate, and is possible exactly when the indicated
partial bijection is defined there. In particular it has
the same feasibility on an actual letter in any public
occurrence of its component. All the projected action
graphs on $U_i^f$ are connected, since the original
component is connected, all column components occur,
and each original step projects to such a step.

For $x\in U$ let $\LL_f(x)$ consist of the words in these
labels feasible from its coordinate in any public occurrence
of the component of $x$. This is well defined, by lifting each
step with the same actual column pair across all row occurrences.
There are at most $|U|$ different languages in this family.
They are precisely those of the visible projected states,
since every projected state has a lift. All labels are kept
simultaneously, including the public index $j$.

\begin{lem}[Rooted components]\label{lem:rooted}
The language determines the rooted projected component up to
an isomorphism preserving every label. The corresponding column
assertion holds with all row indices kept.
\end{lem}

\begin{proof}
For feasible words $w,v$ from a root the endpoints agree
if and only if $(wv^{-1})^M$ is feasible, with inversion
meaning reversal and exchange of the two letters in each
label. Indeed, agreement allows retracing. Conversely lift
the successive applications of $wv^{-1}$ using fixed
representatives. A partial bijection on at most $M$ states
that can be applied $M$ times at a point must start on a
cycle, and by aperiodicity it fixes that point. This gives
agreement by injectivity. Now send a state reached by a
word to the state reached by the same word in any component
with the same root language. The test just proved and
connectivity give a well-defined bijection. Appending one
label verifies preservation of the labelled arrows.
\end{proof}

Two facts control the number of public vertices needed.
First, at most $q_A+v_A$ factors act nontrivially on any
public vertex in total. Indeed, if $U_i^f$ has more than one
state, connectivity gives a nonidentity step there. Its lift
moves a letter in every other occurrence of this same actual
component and changes only $f$. Hence it suffices to count
nontrivial factors on one representative per component. A
component of size $b$ has at most $\log_2 b$ such factors.
Every answer slot has already been aligned with its vertex.

Second, each label with a nonempty domain somewhere can be
replaced by a label inducing the same partial bijections on
\emph{all} the public row sets $U_i^f$, in at least $R_0$
different column indices. Lift the label to a pair of actual
letters. For every occurrence of that column component,
use the same pair. An existing actual row arrow for that pair
changes at most the coordinate $f$. In the new occurrence
the column pair must also agree on every other coordinate,
because a step fixing a row coordinate fixes the corresponding
column coordinate. Thus the new label acts purely on $f$.
Its action on every projected row set is identical, by lifting
with the same actual pair. Such replacements can be found from
the factor relation alone by comparing the partial maps.
Labels with empty domain everywhere can simply be declared
impossible.

\subsection{Correcting posterior probabilities}\label{s:post}

Let $X_0$ be a fresh uniform letter of $U$, with its component
unobserved. We claim that the distribution of $\LL_f(X_0)$
is readable from $F_f$, and that these random languages are
independent over $f$ \emph{for this one common} $X_0$.

Use a walk against distinct public columns. In a step assigned
label $(j,b,b')$, let $B,B'$ be the original and returned
column letters in the factor and $C_1,\ldots,C_M$ the extra
returned letters there. Use the score
\begin{equation}\label{eq:correction}
 |V_j^f|\,\ind_{\{B=b,\,B'=b'\}}\,
       \sum_{r=0}^{M-1}(r+1)\prod_{a=1}^r
                     (1-a\ind_{\{C_a=b\}}).
\end{equation}
Conditional on the actual hidden row before the step and
$B=b$, the projected column reply is uniform on some $k$
possible letters including $b$, with $1\le k\le M$.
This uses \eqref{eq:Rsplit} with a public representative
of the hidden component. Each projected reply determines
the next projected row. The extra replies are independent
with the same law. The expected sum in \eqref{eq:correction}
equals $k$, since, writing $P_r=\prod_{a=1}^r(1-a/k)$, we have
\[
               (r+1)P_r=k(P_r-P_{r+1}),\quad P_M=0.
\]
The first indicator also asks for the input $b$ at a fresh
column, which is uniform. Consequently for any function
$\phi$ of the next projected state, the expectation of the
score times $\phi$ is zero for an impossible arrow and
$\phi$ at the prescribed successor otherwise. The component
of the hidden row is unchanged. Within a walk we may use a
fixed representative of that component. For a fixed hidden component the conditional distribution of the
next projected answer and its extra copies depends only on the
current projected state and the chosen public index. In fact,
fixing that component and the representatives identifies each
posterior with the product supplied by \eqref{eq:Rsplit}.
This permits integrating out every other coordinate in the
single-factor computation.

A word of length at most $R_0$ can be tested at distinct
columns by the replacement property. Multiplying the scores
and integrating backwards gives its feasibility indicator
conditional on the initial letter. To test a conjunction
of words use each followed by its inverse, and concatenate.
Two different languages can be distinguished by a word
of length at most $M^2+1$. Before the first failure a shortest
distinguishing path cannot repeat a pair of states. Starting
with the single class of all visible states, refine by such
words until the classes are precisely the languages. At most
$M$ words suffice because at most $M$ classes occur. These
choices can be made from the single factor. Intersections of
positive tests and inclusion-exclusion now give the law of the
language by \eqref{eq:correction} and Corollary~\ref{cor:decoded}.

For the independence assertion take one conjunction for each
nontrivial factor. Empty-domain tests have success probability
zero and can be handled directly. Put their retraced words in
successive disjoint parts of one walk, replacing labels to
keep all indices distinct. The total length is at most
\[
              2(q_A+v_A)M(M^2+1)\le R_0 .
\]
At a step allotted to a different factor, require in the
current factor \emph{a specified loop}, using exactly
\eqref{eq:correction} with $b'=b$. In particular all
factors use the same list of columns. Given the actual
current row, all projected inputs, posterior replies and
extra drawings at that step have product law across factors.
Backward integration with the loop scores therefore gives
the product of feasibility indicators at the initial row.
The loop requirement keeps each coordinate in place until
its own tests. Omitting it would allow an earlier test to
move an as yet untested coordinate.

On the other hand, after averaging the initial row, the
observable walk record has product law across the factors
by Corollary~\ref{cor:decoded}. For a single factor the
loop steps leave its own success expectation unchanged,
as follows by the single-factor computation above.
Thus the probabilities of all tuples of positive conjunctions
factor. Inclusion-exclusion gives independence of the full
language answers. The same argument applies to a fresh
uniform hidden column.

\subsection{An additive score for each test}\label{s:Jscore}

Fix a test $F$ from \eqref{eq:J}. Choose one root variable
in each row and column component of its constraint graphs.
Give these roots independent uniform actual letters. Then
$J_F(A)$ is the expected number of assignments of the
remaining variables extending the chosen values. In an
extension every variable lies in the actual component of
its root. Choose a public representative of each such
component and use \eqref{eq:Rsplit}. For fixed roots the
number of extensions is the product of the extension counts
in the projected coordinates.

In one factor these counts depend only on the projected
root languages. Indeed, by Lemma~\ref{lem:rooted} one can
replace a rooted row component by any representative of
its language while preserving the action of every pair
of letters of every public column. Do this for all rows
first. Then replace the columns using the column version,
which preserves all newly chosen row labels. Thus even the
choice of representatives for different factors can be
made independently. Averaging, using independence of the
languages and of the original root drawings, gives
\begin{equation}\label{eq:score}
                         J_F(A)=\prod_f T_f(F),
\end{equation}
where $T_f(F)$ is the expected extension count computed
using only the language laws and the cell relations read
from $F_f$.

These are positive rationals. Their denominators divide
$q_A^{a(F)}v_A^{c(F)}$, since the marginal language
probabilities are integer multiples of $1/q_A$ or $1/v_A$.
Numerators before reduction are bounded by $M$ to the
number of variables. There is a fixed finite set of possible
values, independent of $m,l$. A factor trivial at every
public vertex contributes one. Assign a factor the score
$\ord_p T_f(F)$ for any fixed prime $p$. This is a function
of the normalized polynomial and its variable positions.
For unsuccessful decoding define it to be zero, cap its
absolute value at a bound valid for the displayed finite
set and use zero for factors with only singleton classes.
All choices can be fixed in advance, for example by ordering
the public positions. On rich, complete data the total score
is exactly $\ord_p J_F(A)$.

\begin{prop}\label{prop:spanone}
If $\xi$ annihilates all the rows $U_E$, then $\xi\perp L$.
\end{prop}

\begin{proof}
For fixed $m,l$, multiply \eqref{eq:factor} by the score
and sum over the finitely many factors. This shows equality
to zero for the $\xi$-weighted sum of the expected total
scores under the weights $c_P$. First let $l\to\infty$
at fixed $m$. The probability of a non-rich array is
exponentially small, since the slot alphabets have size
at most $M$. The number of factors counted with multiplicity
is at most $d_*l$ times the number of slots, by total
degree. Thus non-rich arrays cost $o(1)$. On rich arrays,
even in an incomplete configuration, there are at most
$2m\log_2 M$ factors with a nonsingleton public class,
by Lemma~\ref{lem:corner}. Now let $m\to\infty$. The
probability of incompleteness is exponentially small, by
independent sampling of components each of probability at
least $1/M$. On the remaining arrays use \eqref{eq:score}.
This proves $\sum_A\xi_A\ord_p J_F(A)=0$ as required.
\end{proof}

\section{A linear estimate independent of the common length}\label{s:linear}

The preceding argument and Lemma~\ref{lem:transfer} imply
$\|\pr_L z\|^2\ll n\Delta$ by choosing a finite spanning
family. For example this already gives exponential loss
for two nonisomorphic tables of the same format repeated
equally often. But $n$ could be increased arbitrarily by
adding the same letters on both sides. We now remove this
dependence.

\subsection{A single perturbation space}

For a table $A$ let $\eta=(h,k,w)$ consist of two real
mean-zero functions of a row and a column respectively,
and a function of a pair with zero average along each
variable. All averages in this definition are uniform.
For $a$ rows and $c$ columns write
\begin{equation}\label{eq:tangent}
 D_{a,c}\eta=\sum_i h(x_i)+\sum_j k(y_j)+\sum_{i,j} w(x_i,y_j).
\end{equation}
The marginals on smaller rectangles have the same form.
Perturb the reference letter array law by the density
$1+\tau D_{a,c}\eta$ for small real $\tau$. For each
experiment $E$ let $\dot H_E(A)[\eta]$ be the derivative
at zero of the observation entropy when \emph{all}
conditional laws in the experiment use this perturbed
initial distribution. The derivative exists and is linear
in $\eta$, since the supports are fixed and all operations
on the probabilities before taking entropy are rational.
Define a row on the fixed finite-dimensional space with
one scalar and one such perturbation per table by
\begin{equation}\label{eq:row}
 {\cal L}_E(\xi,\eta)=
 \sum_{A\in\A} \big(\xi_A H_E(A)+\dot H_E(A)[\eta_A]\big).
\end{equation}
Use an array of size $m+M$ by $m+M$ for each experiment,
ignoring excess private vertices. Extra vertices integrate
out when the retained list uses only the smaller array.

\begin{lem}[Common linearization]\label{lem:linear}
For every finite set $\mathcal E$ of experiments, there is
a constant $C_{\mathcal E}$ such that for any matching of
the two products there is one $\eta$, the same for the
entire set, with
\[
            |{\cal L}_E(z,\eta)|\le C_{\mathcal E}\Delta
                       \qquad(E\in\mathcal E).
\]
The constant admits an effective upper bound.
\end{lem}

\begin{proof}
Take a single square of side $N$ large enough for all the
experiments. Use the successful array law of
Section~\ref{s:grid} on this square. For each experiment
take the corresponding \emph{marginal} of this law and do
all posterior draws from that marginal. In particular we do
not condition on success afresh for each size. The two sides
still correspond under the partial bijections. Each new
initial law has divergence at most $N^2\Delta$ from the
independent array by data processing. We work on one side.

\paragraph{Initial law.}
At word position $d$ of type $A$, the density on one
cell's input pair relative to uniform has a unique expansion
$1+h_d(x)+k_d(y)+w_d(x,y)$ with the indicated zero means.
This does not depend on the choice of cell by exchangeability.
Let $\theta_d=(h_d,k_d,w_d)$. On any of the smaller
rectangles the single-position density takes the form
\begin{equation}\label{eq:smallerror}
  1+D_{a,c}\theta_d+R_d,\qquad
   \sum_d\big(\|\theta_d\|^2+\|R_d\|_1\big)\ll_{\mathcal E}\Delta .
\end{equation}
Here and below finite-dimensional norms may be fixed
arbitrarily. The squared bound follows from marginal
divergences and Pinsker. For the remainder expand in a
product basis of constants and bounded mean-zero functions
of individual vertices. The displayed linear terms account
for all coefficients involving at most one row and at most
one column. For a coefficient involving two or more rows,
condition on the entire column words of the large square.
Given these columns, the row words are independent and
identically distributed, since success is imposed separately
on each row. The absolute value of the coefficient is
bounded by a constant times
\[
 \E\left\|\Prb(X_{1,d}\in\cdot\mid
       \text{all column words})-\mathrm{unif}(U_{A})\right\|_1^2.
\]
Here $X_{1,d}$ denotes position $d$ in the first row word.
Sum over $d$ and use conditional divergence for that one
row word given the columns, bounded by $N^2\Delta$.
The same argument with the roles exchanged handles the
remaining coefficients. This proves \eqref{eq:smallerror}.

\paragraph{Propagation through resampling.}
At a given step let $H$ be the entire record so far, $B'$
the list retained for the draw and $C$ the newly drawn
array. Subscripts $d$ again denote positions in the product.
The list $B'$ is a function of both $H$ and $C$, position
by position. Also $H,C$ are independent given $B'$.
For any record $Y$ write
$\mathrm{TC}(Y)=\sum_d\HH(Y_d)-\HH(Y)$.
This is bounded by the divergence to any product law,
so for $H,C$ it is $O_{\mathcal E}(\Delta)$ by
Lemma~\ref{lem:posterior} applied to the marginal initial
law. We have
\begin{align}
 \sum_d I(H_d;B'\mid B'_d)
 &=\sum_d\big(\HH(H_d\mid B'_d)-\HH(H_d\mid B')\big)
       \nonumber\\
 &\le\mathrm{TC}(H)-\mathrm{TC}(B')\le\mathrm{TC}(H).
 \label{eq:TC}
\end{align}
This uses subadditivity conditional on $B'$. There is
an identical bound for $C$.

Compare the actual law of $(H_d,C_d)$ with the result
of applying only the local transition $\Prb(C_d\mid B'_d)$
to the actual $H_d$. Given $B'_d$, the discrepancy is the
covariance of the two conditional probability vectors
given $B'$, by conditional independence. Hence its
unconditional $\ell^1$ norm is at most
\begin{equation}\label{eq:cov}
 \E\big[\|\Prb(H_d\mid B')-\Prb(H_d\mid B'_d)\|_1
        \|\Prb(C_d\mid B')-\Prb(C_d\mid B'_d)\|_1\big].
\end{equation}
The sum over $d$ is $O_{\mathcal E}(\Delta)$ by Pinsker,
Cauchy--Schwarz and \eqref{eq:TC}. This local transition
is exactly the posterior for the single-position initial
array law, since every new array has the initial marginal.
The $\ell^1$ contraction of a probability kernel thus
allows induction over the draws. In sum over all positions,
the final observation marginals differ by $O_{\mathcal E}(\Delta)$
in $\ell^1$ from running the experiment separately on the
single-position initial laws. The product in \eqref{eq:cov}
is what avoids a square-root loss here.

\paragraph{Entropy.}
Replace the actual entropy by cross-entropy against the
unconditioned product reference. The error is the observation
divergence, $O_{\mathcal E}(\Delta)$. The latter cross-entropy
is a sum of expectations of bounded single-position
self-informations on the reference support. By the preceding
paragraph we may evaluate these using the separate local
experiments. Taylor expansion at the uniform initial array
now gives
\[
       \sum_d \big(H_E(A_d)+\dot H_E(A_d)[\theta_d]\big)
                          +O_{\mathcal E}(\Delta).
\]
Indeed the cross-entropy and entropy derivatives coincide
there since the derivatives of the probabilities sum to
zero. Use \eqref{eq:smallerror} for the remainder, noting
also that the sum of squared deviations of the full local
array densities from one is $O_{\mathcal E}(\Delta)$ by
Pinsker and bounded finite alphabets. Positions outside
a fixed neighbourhood contribute $O_{\mathcal E}(\Delta)$
by the same squared bound and boundedness. All constants
can be bounded with finite operations, for example by
using product indicator bases with a constant and centred
indicators, and bounding derivatives of posterior quotients
where the initial densities lie between $1/2$ and $3/2$.

Finally the actual observation entropies agree on the two
sides. Subtract, taking $\eta_A$ to be the difference of
the two sums of $\theta_d$ over positions of type $A$.
This choice used only the one-cell marginals of the
large square and therefore works for all $E\in\mathcal E$.
\end{proof}

\subsection{The valuations cancel all first variations}

Use the experiments indexed by $m=l$, and for each fixed
$m$ vary all integer arm lengths $r_i$ independently,
even restricting to sufficiently large lengths. We take
differences of the rows \eqref{eq:row} for two length
vectors at the same $m$.

\begin{prop}\label{prop:tangent}
The linear span of these difference rows contains
$(L,0)$, with zeros on all perturbation coordinates.
\end{prop}

\begin{proof}
Suppose $(\xi,\eta)$ annihilates every such difference.
We repeat the factor calculation keeping the first
variation. We use a separate symbol $X_{i,\lambda}$ for
$\lambda^{r_i}$. For fixed $\tau$ near zero, conditional
on the slot letters each arm independently runs its
own kernel $K_\tau$. Indeed only its starting letter is
retained on refreshing the array. The initial density is
strictly positive, so the components of the kernel are
unchanged. Resampling from the posterior uses the same
perturbed law as the forward drawing of the tuple. Hence
the kernel is reversible for the corresponding vertex
marginal, and its limiting kernel is the average in each
component with respect to that marginal.

In the following formula the sums include $\lambda=1$,
with $P_1=J$. With a dot for variation at zero, for $r\ge1$
\begin{equation}\label{eq:powers}
 \left.\frac{d}{d\tau}K_\tau^r\right|_0
  =\sum_{\lambda\ne\mu}
       \frac{\lambda^r-\mu^r}{\lambda-\mu}\,
          P_\lambda\dot K P_\mu
    +\sum_\lambda r\lambda^{r-1}P_\lambda\dot K P_\lambda .
\end{equation}
This follows by differentiating the $r$ factors and summing
geometric progressions. The term with $r1^{r-1}$ vanishes,
since the component indicators are fixed by $K_\tau$.
The constant part at $X=0$ in \eqref{eq:powers} is exactly
the derivative of the limiting kernel. Indeed, differentiating
the stationary averaging projection $J_\tau K_\tau=J_\tau$
gives $\dot J P_\mu=J\dot K P_\mu/(1-\mu)$ for $\mu\ne1$,
and $\dot J J=0$, while $\dot K J=0$.

Write $p_o$ for the unperturbed probability of observation
$o$, and $c_o$ for its limit with all arms long. On the
possible configurations $p_o$ is a polynomial in $X$ with
positive constant $c_o$. Its derivative before interpolation
is a polynomial in $X$ plus a sum of such polynomials times
single $r_i$, by \eqref{eq:powers} and the product rule.
Write $\dot p_o^{[0]}$ for the part having no explicit $r_i$
factor. Then $\dot p_o^{[0]}(0)=\dot c_o$, since the joint
slot law can also be differentiated before running the arms.

The assumed linear combination is constant in the lengths.
The same proof as in Lemma~\ref{lem:logs} allows extraction
of the part with no explicit $r_i$, followed by the same
substitution $X_{i,\lambda}=t_i^{d_\lambda}$. Indeed the
coefficient of a given base in one length is now a polynomial
of degree at most one in that length. Its largest nonzero
base cannot be cancelled by smaller bases. The remaining
tail after division tends exponentially to zero times at
most a linear factor, by absolute convergence and the gap
to the next base. Apply this argument successively in
each variable.

In the entropy variation the coefficient of $\log p_o$
is $-\dot p_o$, and the sum of the other derivative terms
is zero. After the substitution, write $P_o=p_o/c_o$
for the normalized polynomial. The loop argument of
Lemma~\ref{lem:logs} therefore gives, for each normalized
irreducible $G$,
\begin{equation}\label{eq:varweights}
           \sum_A\sum_{o\ {\rm for}\ A}
           (\xi_A c_o+\dot c_o)\,\ord_G P_o=0 .
\end{equation}
Only the original polynomials are factored. We never have
to differentiate an irreducible factor.

Multiply by the original scores in Section~\ref{s:Jscore}
and sum over $G$. On each rich and complete observation the
total score is the same number $\ord_p J_F(A)$, regardless
of the component configuration or endpoints. Summing over
all observations gives $\sum_o c_o=1$, $\sum_o\dot c_o=0$
for each table. To justify discarding the exceptions now
use $l=m\to\infty$ together. There are only polynomially
many slots in $m$, since each walk length is at most the
fixed $R_0$. The total degree is polynomial. Also
$|\dot c_o|/c_o$ is bounded by a polynomial in $m$
for the fixed perturbation. Indeed the limit weight is
the probability of the public component configuration
times a product of the within-component marginal endpoint
probabilities. All steps preserve the relevant components.
The relative derivative for the configuration is at most
$\|D_{m+M,m+M}\eta\|_\infty=O_\eta((m+M)^2)$,
and the same bound up to a factor two holds for each
conditional marginal. Richness or completeness fails
with probability exponentially small in $m$ under $c_o$,
by a union bound over polynomially many slots. Thus the
exceptions contribute $o(1)$ even with the derivative
weights. We obtain
$\sum_A\xi_A\ord_p J_F(A)=0$ for every $F,p$.
The desired containment follows by finite-dimensional
duality.
\end{proof}

Choose finitely many such rows spanning $(L,0)$ in the
sense of containment. By Lemma~\ref{lem:linear} applied to
all the underlying experiments together,
$\|D_0z\|_1\ll\Delta$. The input terms have sum at most
$\Delta$ by $P\le\min(q_S,q_T)\min(v_S,v_T)$. Thus the
linear lower estimate holds. We next show how to certify
the finite spanning calculation without a zero test for
determinants involving logarithms.

\subsection{An effective cutoff for the space of rows}\label{s:cutoff}

Fix $m=l$ and work with the separate variables $X_{i,\lambda}$
before interpolation. For each observation of each table
write $Q_o(X)=p_o(X)/c_o$. Choose a computable common
lower bound on the arm lengths so that the sum of the
absolute values of the nonconstant terms of each $Q_o$
at the given parameters is below $1/2$.
All coefficients are real algebraic numbers by spectral
decomposition of rational matrices. This applies to the
coefficients of the variations as linear forms in rational
bases by \eqref{eq:powers}.

In subtracting the infinite-length limit of
\eqref{eq:row}, the terms involving $\log c_o$ cancel.
Indeed $c_o$ is constant within a given table and
configuration of components, and the total probability
of that configuration and its variation are independent
of the lengths. Thus the remaining row is
\begin{equation}\label{eq:series}
    \sum_{j=0}^b r_j\Phi_j(X),\quad r_0=1,\qquad
    \Phi_j=\sum_o P_{oj}(X)\log Q_o(X),\quad Q_o(0)=1,
\end{equation}
where $b$ is the number of arms and the $P_{oj}$ are
polynomials with linear-form coefficients. By the
successive largest-base argument, the common kernel of
the length differences equals the common kernel of all
Taylor coefficients of the $\Phi_j$, \emph{grouped} by
the vectors
\[
          \beta(a)_i=\prod_\lambda\lambda^{a_{i,\lambda}}
                     \quad\text{for a monomial }X^a.
\]
Indeed the difference from the limit must vanish, and
conversely grouped vanishing suffices by absolute convergence.
For each fixed base there are only finitely many terms.

Here is a finite bound for this linear algebra. The case
without eigenvalues below one is immediate. Otherwise write
$\lambda_*,\lambda^*$ for the smallest and largest eigenvalues
strictly below one. Let $d\ge1$ bound the degrees of all
$P_{oj},Q_o$, let $N$ be the number of observation terms
including table choices, and let $\mathcal B$ be the set of
monomials occurring in any $P_{oj}$ together with $1$.
Put $k_0=|\mathcal B|$, $D=d(1+Nk_0)$.
It suffices to retain the groups with
\begin{equation}\label{eq:cut}
                   \prod_i\beta(a)_i\ge\lambda_*^D .
\end{equation}
In particular one can expand through any order $J$ with
$(\lambda^*)^{J+1}<\lambda_*^D$ and then use only
comparisons of real algebraic numbers.

To prove the bound, set
\[
    \omega(a)=-\log\prod_i\beta(a)_i,\qquad
    \mathcal D X^a=\omega(a)X^a,\qquad
    P_*(t)=\prod_{X^a\in\mathcal B}(t-\omega(a)).
\]
Then $\mathcal D$ is a derivation with constant weight
on each group, and
\begin{equation}\label{eq:clear}
                  \left(\prod_o Q_o^{k_0}\right)
                   P_*(\mathcal D)\Phi_j
\end{equation}
is a polynomial of degree at most $D$. In the product
rule all terms leaving the logarithm untouched cancel
since $P_*(\mathcal D)P_{oj}=0$. For $i>0$,
$\mathcal D^i\log Q_o$ has denominator $Q_o^i$
and numerator of degree at most $id$, by induction.
This proves the degree claim.

Evaluate on any vector killing all grouped coefficients
in \eqref{eq:cut}. Neither $\mathcal D$ nor multiplication
by an ordinary polynomial can restore a coefficient in
these groups, since base products only decrease on
multiplication by monomials. Yet the polynomial
\eqref{eq:clear} has \emph{only} groups in \eqref{eq:cut},
by its degree bound. Thus all its grouped coefficients
vanish. The clearing polynomial has constant term one,
so we can cancel it in grouped series, either recursively
in decreasing order of base product or by formal geometric
inversion. Each remaining group outside \eqref{eq:cut}
has weight strictly greater than every root of $P_*$.
Hence all grouped coefficients of $\Phi_j$ vanish as well.
Equivalently one can do the argument in the ring of
series indexed by the vectors $\beta$. Every index has only
finitely many factorizations since each letter exponent is
bounded for a fixed base vector. The weights add under
multiplication, and grouping is a ring map commuting with
$\mathcal D$. The logarithms used in this proof never have
to be tested for algebraic relations.

Consequently the span of the difference rows at each
fixed $m=l$ has a computable real algebraic basis.
Once $L$ is known, enumerate these spaces until their
sum contains $(L,0)$, which terminates by
Proposition~\ref{prop:tangent}. Its dimension is known
exactly. Enumerate actual difference rows from these designs
with the specified lower bounds on lengths, and enclose
minors by rational intervals at increasing precision until
a nonzero minor of that dimension is certified. These
entries are computable finite sums involving logarithms
of positive rationals. The certified inverse minor and
Lemma~\ref{lem:linear} give an effective constant for
the lower bound in \eqref{eq:finite}. In dimension zero
no experiment is needed.

\section{Arithmetic reconstruction and bounded losses}\label{s:arithmetic}

\subsection{Exact cancellation of injective factors}

We start with two finite products $S,T$. We use the elementary
homomorphism-count principle of Lov\'asz \cite{Lov}. When
$q_S=q_T$, $v_S=v_T$ and all $J_F$ agree, all homomorphism
counts agree. Inclusion-exclusion on coincidences of variables
of the same sort gives agreement of injective homomorphism
counts, since each quotient is another allowed test. Apply this
to the entire relation of $S$, and then of $T$. Injections in
both directions and equal sizes give bijections preserving and
reflecting the relation. The output labels are exactly its classes
of cells. This proves table isomorphism.

For arbitrary formats, equality of all $J_F$ is therefore
equivalent to
\begin{equation}\label{eq:stable}
        S\times I_{q_T,v_T}\iso T\times I_{q_S,v_S}.
\end{equation}
The large auxiliary factors can be removed exactly as follows.

\begin{lem}\label{lem:cancel}
Suppose all $J_F$ agree. Write $q_S:q_T=i:i'$ and
$v_S:v_T=j:j'$ in lowest terms. There is a common table $A$
with
\[
                 S\iso A\times I_{i,j},\qquad
                 T\iso A\times I_{i',j'}.
\]
\end{lem}

\begin{proof}
Classify row components within $S$ by isomorphism preserving
all arrows labelled by pairs of \emph{actual column letters},
without any permutation of these labels. In a product
$S\times I_{a,c}$ each class has its multiplicity multiplied
by $a$ and distinct classes remain distinct. Indeed, the row
copy is fixed by every arrow. Pairs of columns in the same
copy give the old labels, and columns in different copies
give nowhere defined arrows. An isomorphism of whole tables
induces a bijection of such classes, since the same renaming of
all column labels is used for every component.
By \eqref{eq:stable} corresponding multiplicities $l,l'$ in
$S,T$ satisfy $q_T l=q_S l'$. Thus $i$ divides each such
multiplicity in $S$ and $i'$ each in $T$. Likewise $j,j'$
divide the column class multiplicities.

Group identical row components into $i$ equal collections
in $S$, and column components into $j$ equal collections.
Use the isomorphisms with the first collection. A relation
requires both row letters to be in the same collection,
and the same for columns. Within collections we can transport
the rows first with actual columns held fixed, and the columns
next with the transported rows fixed. This proves equivalence
to a product of the first rectangle with $I_{i,j}$. The
same decomposition holds on the other side. The two first
rectangles have identical format and identical $J_F$, hence
are isomorphic.
\end{proof}

\begin{cor}\label{cor:integer}
An integer vector belongs to $L^\perp$ if and only if its
positive and negative parts give two products satisfying
\eqref{eq:stable}. Moreover $W\subseteq\ker B$ and
\eqref{eq:mainspan} holds.
\end{cor}

\begin{proof}
All $J_F$ are positive rationals, so agreement of every
prime valuation is exactly agreement of these numbers.
The expression $h-\log e$ is additive and zero on an
injective table. So is $U_E$. Indeed the posterior operations
on an injective factor never change the letter associated to
a public vertex. Its public letters can be read at the ends
of the arms, and no private letter of that factor is read.
The parameters of the experiment, including $M$, are fixed
on taking products. The construction remains well defined on
a larger table even when those parameters would be too small
for its separate reconstruction. Equation~\eqref{eq:stable}
therefore annihilates both expressions on the integer kernel.
This kernel spans $L^\perp$ over $\R$, by rationality.
The claim for $B$ follows by adjoining the two input rows,
and Proposition~\ref{prop:spanone} proves the other inclusion
in \eqref{eq:mainspan}.
\end{proof}

For two single tables, if their powers of the same positive
order are isomorphic, their formats and all their positive
homomorphism counts agree after taking the corresponding
roots. Thus the original tables are isomorphic. A second
useful observation concerns tests with only one constraint.
With four distinct variables and fibre sizes $k_d$,
\begin{equation}\label{eq:collision}
                       J_F=\frac{\sum_d k_d^2}{qv}.
\end{equation}
This is one for an injective table, and greater than one
otherwise. Hence if positive real multiples of the valuation
columns of two tables agree and at least one has a collision,
then both have collisions and the ratio of the multiples is
rational. Just use any nonzero prime valuation in
\eqref{eq:collision}. No arithmetic independence of logarithms
is needed.

\subsection{Finding the basis and attaining the upper bound}

Enumerate tests and primes and, at the same time, integer
vectors testing \eqref{eq:stable} by finite isomorphism search.
When the ranks of the rational spans of the valuation rows
and the certified integer relations sum to the length of the
list, both spaces are known. This terminates by
Corollary~\ref{cor:integer}, giving the matrix $D_0$
needed in Section~\ref{s:cutoff}. We assert no useful
complexity bound.

First consider $D_0z=0$. By Lemma~\ref{lem:cancel} match
the common factor in full, and $\min(i,i')$ row copies
and $\min(j,j')$ column copies in the injective factors.
This gives a common rectangle with exactly
$\min(q_S,q_T)\min(v_S,v_T)$ cells, achieving the bound
from the input sizes. Each of its projections retains a
fraction at least $\exp(-\Psi(z))$ on each side.

For arbitrary $z$ restrict to the rational polyhedral cone
where both $x$ and $D_0x$ have the prescribed weak signs of
$z$ and $D_0z$, imposing zero at every zero coordinate.
The integer points of this cone are generated additively by
a computable finite set. Indeed, cut at unit $\ell^1$ norm,
take integer generators for the vertex rays, and round
down the coefficients in a nonnegative representation.
The remainder is an integer point in a bounded box in the
cone. Include all such points in the generating set.

In a representation of $z$ collect the generators $g$ with
$D_0g=0$ in $z_0$. The remaining generators each contribute
at least one to $\|D_0z\|_1$, without cancellation. Thus
$\|z-z_0\|_1\ll\|D_0z\|_1$, with an effective constant
since there are finitely many cones. No coordinate of $z_0$
overspends the corresponding coordinate of $z$ in absolute
value. Its positive and negative parts give two products
with a common rectangle as in the preceding paragraph.
Their loss is
\[
       |z_0\cdot\log q|+|z_0\cdot\log v|
                                      \ll\Psi(z).
\]
Match equal positions of the original products completely,
and restrict each of the remaining $\|z-z_0\|_1$ positions
to a single cell. The additional logarithmic loss on the
triple counts or on any projection is $O(\|D_0z\|_1)$.
All these constants admit rational upper bounds. This
proves Theorem~\ref{th:finite}.

\section{Passing to the line}\label{s:line}

\subsection{Reading words under a change of law}
There is a difficulty with overlaps even if the usual dimension
formula holds. An almost full collection of pairs may have
exponentially small mass with an exponent tending to zero.
An exceptional set of probability merely $o(1)$ could contain
all of it. We give a useful uniform form of the grid estimate.

For a finite alphabet of real digits with probability $p$
write $\pi_n(w)=\sum_{i\le n} b^{-i}w_i$ and
$C_n(w)=\lfloor b^n\pi_n(w)\rfloor$. Use the positive
support of $p$. Put $h=\HH(p)$.
\begin{lem}\label{lem:grid}
Suppose $\HH_{p^n}(C_n)=nh+o(n)$. Then for each $\delta>0$
the $p^n$-probability that the grid cell occupied by a random
word has $p^n$-mass greater than $\exp(-n(h-\delta))$
is exponentially small. For any laws $\sigma_n$ with
$\dd(\sigma_n\|p^n)=o(n)$,
\[
 \HH_{\sigma_n}(C_n)=nh+o(n),\qquad
 \HH_{\sigma_n}(w\mid C_n)=o(n).
\]
\end{lem}

\begin{proof}
Write $S_n(t)$ for the sum of the $t$-th powers of the masses
of $C_n$ under $p^n$. The block argument for $L^t$ sums
(cf.\ \cite{SS}) gives, for $1<t\le2$,
\begin{equation}\label{eq:moments}
             S_{m+n}(t)\le C^{t-1} S_m(t) S_n(t).
\end{equation}
Indeed group the first $m$ letters by their cell. At any
final cell only boundedly many groups contribute since
the suffix has bounded range at the scale $b^{-m}$.
Taking the power costs this bound to the power $t-1$.
Within each group use convexity for the conditional mixture
over the first words. For a fixed first word the suffix
grid differs from the original suffix grid by a translation.
Each translated cell meets at most two old cells, so the
sum is bounded by $2^{t-1}S_n(t)$, by first splitting the
old cells along the new boundaries. This proves
\eqref{eq:moments}.

Choose $m$ so large that
$\HH_{p^m}(C_m)-\log C>m(h-\delta/3)$.
At $t=1$ the derivative of $\log S_m(t)$ is
$-\HH_{p^m}(C_m)$. Choose a fixed $t>1$ sufficiently close
to one and iterate \eqref{eq:moments} to get
$S_n(t)\ll\exp(-(t-1)n(h-\delta/2))$.
This gives the exponential exceptional mass bound by
summing on the heavy cells. If the exceptional probability
is $a$ and the new probability is $a'$, binary divergence
gives $a'\log(1/a)\le\dd(\sigma_n\|p^n)+\log2$,
with the zero case immediate. Thus the new exceptional
probability tends to zero. The grid cross-entropy against
the original law is at least $(1-o(1))n(h-\delta)$
when $h>\delta$. Subtracting at most $o(n)$ for divergence,
letting $\delta\downarrow0$, and using \eqref{eq:KL} on
words proves the assertions, also when $h=0$.
\end{proof}

\paragraph{The dimension input.}
For digits with no exact word coincidences and $h\le\log b$,
the assumption of Lemma~\ref{lem:grid} follows from the
entropy-rate formula on the line \cite{Entropy,KK}.
Indeed the level-$n$ random map has entropy $nh$, and the
Lyapunov exponent is $\log b$. The infinite sum law is
exact dimensional \cite{FH} with dimension $h/\log b$.
To see the required lower entropy bound, the probability
of the cell of a typical point is at most its ball mass
of radius $2b^{-n}$. Apply Fatou to the normalized
self-information. Changing from the infinite sum to the
first $n$ digits changes the cell by a bounded amount, and
the reverse bound on entropy is just the word entropy.
This also applies on any fixed grouping into blocks.
With exponential separation one can instead use \cite{Hoc}.
With strong separation or bounded occupancy of prefix
cells the entropy bound follows immediately by counting.

For the two input alphabets condition \eqref{eq:regular}
gives no word coincidences by holding the opposite input
fixed, and $\max(\log q,\log v)\le h_S$ by conditioning.
Thus the lemma is available on all three axes. The input
pair set has Hausdorff and upper box dimension $s_b(S)$
by the two exact dimensional input measures and the
prefix covering bound. For the output set use any
probability on $D$ of entropy $\min(\log |D|,\log b)$
to attain the smaller of one and the similarity dimension.

\subsection{Necessity in Theorem~\ref{th:geo}}
At times $t\to\infty$ use cells of side $\e^{-t}$ on the
line and prefixes of lengths $\lfloor t/\log b\rfloor$
and $\lfloor t/\log b'\rfloor$. Each grid label and the
corresponding prefix cell determine one another up to
bounded multiplicity, since all tails are bounded at
the indicated scale. For a match as in part 1, choose on a
subsequence $\exp(st+o(t))$ points of $E$ with input pairs
$\e^{-t}$-separated and sample them uniformly. Use the
corresponding image points. Each input pair of prefixes on
the source side accounts for at most boundedly many samples.
Each input pair of prefixes on the target side accounts for
at most $\exp(o(t))$ samples, by the inverse H\"older bounds
and separation in the source. More explicitly the bound for
any fixed exponent $\alpha$ is $O_\alpha(\exp(2(1-\alpha)t))$.
Since both ambient numbers of input pairs of prefixes are
$\exp(st+O(1))$, the two laws of input word pairs have
divergence $o(t)$ from the respective uniform laws.

Choose arbitrary addresses of the input points on both
sides and use the induced difference addresses. The
previous bounds hold for any such choices. On each axis
data processing gives divergence $o(t)$ from the natural
product letter law. Thus by Lemma~\ref{lem:grid}, conditional
on its geometric cell a word costs $o(t)$ nats. The geometric cells on the two sides
also have conditional entropy $o(t)$ in both directions by
the H\"older bounds. Hence the two words on each axis have
conditional entropies $o(t)$ in both directions.

In the forward version sample separated image pairs and
pick a preimage for each. Now the forward bounds control
the number of samples per source prefix pair. They give the
forward conditional entropy bounds for individual axes.
The reverse bounds follow by subtracting the two entropies
on that axis, which agree up to $o(t)$ by \eqref{eq:rates}
and \eqref{eq:KL}. In this argument the image must have
full dimension. Even injectivity is unnecessary if one uses
only this forward conclusion.

Lemma~\ref{lem:information} and Theorem~\ref{th:finite}
give the two input equalities and, for every test and prime,
\[
       \frac{\ord_p J_F(S)}{\log b}
         =\frac{\ord_p J_F(T)}{\log b'} .
\]
If either table has a collision, \eqref{eq:collision}
makes the ratio of the logarithms rational. Choose
$a\log b=c\log b'$ with $a,c$ positive integers.
The displayed relations imply equality of all $J_F$ for
$S^a,T^c$, and the input equalities give equality of formats.
Thus $S^a\iso T^c$ by Section~\ref{s:arithmetic}.
If the uniform gap failed, take matches with exponents
tending to one and the relevant upper box dimensions tending
to $s$. For each take $t$ large enough on a good subsequence
to make the logarithms of the finitely many H\"older
constants $o(t)$ along the chosen sequence. The proof just
given applies unchanged, reversing a two-sided match if
necessary. This proves the gap.

\subsection{Realization with a common sequence of choices}\label{s:realize}

Suppose first that there is a common-power isomorphism.
Group letters accordingly. We have a common base $\beta$
and three matched alphabets, although the real values of
the letters on the two sides may differ. Each new digit
represents one block, scaled so that its contribution
in the first position is that digit divided by $\beta$.
The no-coincidence condition is inherited. In the strongly
separated case the address metric on each projection is
bi-Lipschitz equivalent to its prefix metric. The block
bijections implement the assertion about the whole graph.

More generally choose a probability on the matched cells
with each marginal entropy at most $\log\beta$. At block
length $j$ take its independent product. Denote by $h_i$
the marginal entropies, and by $h_0$ the cell entropy.
Retain only typical words in all three projections and
for the cells, with word probabilities at most
$\exp(-j(h_i-\delta_j))$ and at least
$\exp(-j(h_i+\delta_j))$. Also require that in the real
grid on each side the occupied projection cells have masses
at most $\exp(-j(h_i-\delta_j))$ under the corresponding
unconditioned marginal. By Lemma~\ref{lem:grid} and the
law of large numbers we can take $\delta_j\downarrow0$
slowly so that the retained probability tends to one.

In each marginal word alphabet join two distinct retained
words when their prefix sums on \emph{either} side are
within $C\beta^{-j}$, where $C$ exceeds every possible
difference of normalized tails by at least one. A grid cell
contains at most $\exp(2j\delta_j)$ retained marginal words,
by the lower bound on each word probability. Thus these
graphs have degree $\exp(o(j))$ or less. Colour them
greedily. One triple of colours keeps a set of cell words
of probability at least $\exp(-o(j))$. Condition on this
set. The largest word probabilities for the cells and
for each marginal are now at most
$\exp(-jh_i+o(j))$ for $i=0,1,2,3$.

Use these conditional laws independently for successive
lengths $j=j_0,j_0+1,\ldots$. All choices give a compact
matched graph. Indeed, two projected addresses first
differing in block $j$ have distance between
$\beta^{-N_j}$ and $C'\beta^{-N_{j-1}}$ on both sides,
where $N_j$ is the cumulative length. This proves both that
each coordinate map is well defined and that it is
quasi-Lipschitz, since $j=o(N_j)$. A ball of diameter
less than $\beta^{-N_j}$ fixes all completed blocks through
$j$ in that coordinate, or in the pair if using the pair
metric. The probability bounds give Hausdorff dimension at
least $h_i/\log\beta$ in each case.

First use uniform independent inputs. This attains the
full pair dimension and both full input dimensions. For
the full output dimension choose a distribution on output
letters of entropy $\min(\log|D_{\rm block}|,\log\beta)$,
lifted by a choice of one cell per letter. The two input
marginal entropies cannot exceed their alphabet bounds.
Apply the construction again. When both input alphabets
are nontrivial, take cells attaining the smallest and
largest real digit differences on the source side. They
differ in every coordinate, hence so do their matched
cells. Repeating each of these cells as a long initial
prefix gives two branches separated on all three axes
on both sides, because their respective fixed points
are different. Use the first construction behind one
prefix and the second behind the other. The union realizes
part 2 with a single match. A trivial input alphabet
forces injectivity and the first construction already
attains the full output dimension.

Finally let both tables be injective and suppose the two
input rates agree. For each successive physical time $j$
take word lengths $\lfloor j/\log b\rfloor$ and
$\lfloor j/\log b'\rfloor$. The respective row counts
are within bounded factors and likewise for the columns.
Match arbitrary subsets of the smaller cardinality on
each axis and their whole product. Output words are then
matched uniquely. The uniform law on this rectangle is
bounded by a fixed multiple of the uniform cell law on
either side. The typicality and colouring argument applies
with physical block length $j$, since the marginal rates
agree and the output rate is the sum of the two input
rates. The cumulative rounding error after $j$ blocks is
$O(j)$ in log scale, negligible compared to the cumulative
time. This proves Theorem~\ref{th:geo}.

\subsection{Changing tables with the scale}\label{s:change}

For an infinite list of tables from $\A$, assign each
position a time increment in a fixed compact subinterval
of $(0,\infty)$. Give each of the three word spaces the
distance $\exp(-t)$ for two words with a longest common
prefix of total time $t$. The graph consists of all paths
through the successive tables. Suppose the count vector
of completed positions by time $t$ is $ts+o(t)$.
Take a second such graph with vector $ts'+o(t)$. These
prefix metrics also describe Euclidean digit systems with
uniform separation and bounded normalized tails, for
instance with finitely many uniformly separated difference
tables using sufficiently large bases.

\begin{cor}\label{cor:inhom}
If the input pair dimensions agree, a quasi-Lipschitz
match on a set of full upper box dimension exists if and
only if $s-s'\in W$. In that case one may match compact
products of full-dimensional input sets, retaining the
full Hausdorff dimension of each of the three projections.
\end{cor}

\begin{proof}
In the prefix metric the input dimension is
$s\cdot\log e$ and each projection dimension is the
rate of its alphabet size, by counting and the product of
uniform laws on that alphabet. Necessity follows by the
same sampling argument, since words are themselves the
cells up to a bounded number of positions.
For sufficiency let $\epsilon(t)\downarrow0$ bound the
relative errors in the two count vectors for all times
at least $t$. Use successive intervals starting at $t$
with length $r(t)=\sqrt t+t\sqrt{\epsilon(t)}$, starting
at a large positive time. The count vectors in each
interval are $r(t)s+o(r(t))$ and $r(t)s'+o(r(t))$.
By Theorem~\ref{th:finite} the two rectangles can be
matched with $o(r(t))$ logarithmic loss on every axis.
Take their infinite product, fixing any initial input
pairs. Since $r(t)=o(t)$ the matches are quasi-Lipschitz.
The full dimensions follow by taking uniform laws on
the retained alphabet of each block, separately for the
pairs and each projection. Every combination of retained
output blocks has a preimage, by the rectangle construction.
\end{proof}

\section{Tensor prices}\label{s:prices}

Write the tensor of $A$ as $\sum_{x,y} e_x\otimes e_y\otimes
e_{A(x,y)}$. Products mean Kronecker products. Write
$\langle r\rangle$ for the diagonal three-tensor of size $r$,
so $\langle r\rangle\otimes S$ is a direct sum of $r$ copies.
This differs from the injective table $I_{i,j}$. In the three
models of Theorem~\ref{th:price} we ask for
\[
          \langle r\rangle\otimes S\otimes C
                        \ \longrightarrow\ T\otimes C
\]
by local matrices, with the option of taking a Euclidean limit
in the nonnegative model. That limit is taken for fixed formats
and fixed $C$. A catalyst is always finite and nonzero.

Over a number field $K$ use the height
\[
 {\cal H}(P)=\prod_\nu\|P\|_\nu^{[K_\nu:\Q_{\nu_0}]/[K:\Q]}
\]
of a nonzero local matrix. Use absolute values extending the
ordinary ones on the completions of $\Q$, the Euclidean
operator norm at infinity and the maximum entry norm at finite
places. Here $\nu_0$ is the place below $\nu$. For any column
with $a>0$ nonzero entries, at each infinite place its norm
is at least $\sqrt a$ times their geometric mean in absolute
value. At each finite place the maximum dominates that mean.
The product formula therefore gives
\begin{equation}\label{eq:sparse}
             {\cal H}(P)\ge\sqrt{\max_j|\supp P_{\bullet j}|}.
\end{equation}
All matrix costs are subadditive under composition and tensor
product, and tensoring with an identity leaves them unchanged.
For the finite-place norm this uses the ultrametric inequality.

\subsection{From paths to matched distributions}

Here we first work without catalysts. Let the two products
have total length $O(t)$ as $t\to\infty$. For a nonnegative
operation with an arbitrary nonnegative scalar attached to
each source edge, let $W_b$ be the weight arriving at output
triple $b$, including any off-target output. Thus $W_b$ is
a sum over the $r e_S$ source edges of a scalar times a
product of the corresponding three matrix entries. Set
\[
         M_*=\sum_b W_b,\qquad
         L_*=\sum_{b\in T}\min(1,W_b).
\]
The notation $b\in T$ means an edge of the target.

\begin{lem}\label{lem:paths}
Suppose $\log r=o(t)$,
$L_*\ge e_T\exp(-o(t))$ and $M_*\le e_T\exp(o(t))$.
Then $\log e_T\le\log e_S+o(t)$. If the two log sizes agree
up to $o(t)$, every marginal entropy of $T$ is at most that
of $S$ plus $o(t)$. If also the marginal entropies agree
up to $o(t)$, then $\Delta=o(t)$.
\end{lem}

\begin{proof}
Normalize the path weights by $M_*$ to obtain a law $Q$
on a source edge $A$ (including its copy index) and a
possible output triple $B'$. Use a new law $P$ with output
distribution $\min(1,W_b)/L_*$ on $b\in T$ and with the
old posterior on the source given the output. Then
\[
 \dd(P\|Q)\le\log(M_*/L_*)=o(t),\qquad
 \dd(P_{B'}\|\mathrm{unif}(T))\le\log(e_T/L_*)=o(t).
\]
Given $A$, under $Q$ the three outputs are independent,
each depending only on its own source label (with copy
index). By the conditional divergence identity, with
entropies under $P$,
\[
    \sum_{i=1}^3\HH(B'_i\mid A_i)-\HH(B'\mid A)
                       \le \dd(P\|Q).
\]
Indeed subtracting the conditional entropy from the sum
of conditional cross-entropies gives the expected conditional
divergence, and each cross-entropy dominates the corresponding
entropy. Under $P$ any two output letters determine the third.
Bounding $\HH(B'\mid A)$ by the two terms other than $i$
shows that $\HH(B'_i\mid A_i)=o(t)$ for each $i$. In
particular $\HH(B'\mid A)=o(t)$, so
\[
               \log e_T-o(t)\le\HH(A)\le\log(r e_S).
\]
At equal rates the source distribution has divergence $o(t)$
from uniform too. Discard the copy index at cost at most
$\log r$ in each conditional entropy. By \eqref{eq:KL}
the three marginal entropies on each side agree with the
corresponding reference values up to $o(t)$. This gives the
claimed inequalities, and at equality the reverse conditional
entropies are $o(t)$ as well. Apply
Lemma~\ref{lem:information}.
\end{proof}

A nonnegative border restriction without catalyst provides
such weights, by approximating the target to total absolute
error at most $e_T/2$. For a sparse restriction over any
field of cost $o(t)$, first count paths. Every nonzero target
entry needs at least one path of nonzero entries, and their
total number is at most $e_S\exp(o(t))$. This gives the
log-size inequality. At equal log sizes up to $o(t)$,
replace the three matrices by their zero-one supports.
Then $L_*=e_T$ and $M_*\le e_T\exp(o(t))$, so the rest
of Lemma~\ref{lem:paths} applies. By \eqref{eq:sparse}
this includes the height model. The lemma also covers
small total absolute error for nonnegative operations
without a catalyst. We do not iterate an approximate
catalyst return.

\subsection{Removing arbitrarily large common resources}

We give the upper estimate in a form useful also with
catalysts. All distances use the ordinary Euclidean norm.
Write $d=\dist(z,W)$.
\begin{lem}\label{lem:round}
There exists $z_0\in L^\perp\cap\Z^k$, in the same closed
orthant as $z$ and with $|(z_0)_i|\le |z_i|$, such that
\[
             \|z-z_0\|\le C(1+d),\qquad
             \dist(z_0,W)\le C.
\]
\end{lem}

\begin{proof}
Starting at $z$, subtract a nonzero vector of $W$ with the
same weak signs and supported on the currently nonzero
coordinates, scaled up until one coordinate becomes zero.
Continue while possible. The remainder $y$ lies in a closed
coordinate face of the orthant meeting $W$ only at zero.
The finitely many such faces have a positive separation on
the unit sphere from $W$, hence $\|y\|\le C d$.
The vector $z-y\in W$ lies in the intersection of the
orthant with the rational space $L^\perp$. This cone is
generated by finitely many integer rays, as one sees by
cutting it at unit $\ell^1$ norm. Write $z-y$ as a nonnegative
combination of these generators and round the coefficients
down to integers. This changes the sum by a bounded amount
and does not overspend any coordinate.
\end{proof}

First we prove the upper bound. On the products belonging to
$z_0$ in Lemma~\ref{lem:round}, use the factorizations in
Lemma~\ref{lem:cancel}. To make $I_{i',j'}$ from $I_{i,j}$
cover the target by
$\lceil i'/i\rceil\lceil j'/j\rceil$ disjoint rectangles of
sizes at most $i$ by $j$. Use one source copy per rectangle,
sending the corresponding subrectangle bijectively to it.
Its output labels are exclusive to that rectangle. The
three matrices are zero-one with at most one nonzero per
column, and bounded row multiplicity. Their heights and
the number of copies are bounded in terms of $\A$. The
same works in reverse. Match shared positions identically.
To handle leftover letters one can extract a single cell
of any source, or construct a target from one scalar copy
per nonzero entry. This proves the upper bound with
$O(1+d)$ cost in all models, and proves a bounded cost for
the conversions on $z_0$ alone.

Now suppose a lower estimate in \eqref{eq:price} fails.
Take a sequence with $d>0$ and the corresponding sum on
the left $o(d)$. Pass to a subsequence with fixed models,
which need not be the same in the two directions. Take
tensor powers $k'$ large enough that $k'd\to\infty$.
Apply Lemma~\ref{lem:round} to $k'z$, giving $z_0$.
Tensor the powered conversion with the bounded-cost
conversion for $z_0$ in the \emph{opposite} direction,
over the field of the original conversion if appropriate.
Move all common table positions to the catalyst. Between
the two remaining products the count difference is
$z'=k'z-z_0$, with
\[
 \|z'\|_1=O(k'd),\qquad \dist(z',W)=k'd+O(1),\qquad
                  Bz'=k' Bz+O(1),
\]
by $W\subseteq\ker B$. The products can be taken to be
the positive and negative parts of this same vector in
both directions.

For each instance separately, iterate the adjusted conversion
$l$ times with just one copy of its current catalyst.
Produce this catalyst initially from finitely many scalar
copies, and extract one scalar from it at the end by a
nonzero entry and rescaling. This costs a fixed finite
amount per instance independent of $l$. The border preorder
is transitive and compatible with tensor product, by fixing
a final approximation first and then using continuity for
the earlier one. Thus the same argument works for it.
Choose $l$ so large that the fixed overheads in all required
directions are $o(lk'd)$. We have obtained conversions
without catalysts of cost $o(t)$ at $t=lk'd$ and of total
length $O(t)$, with $\dist(l z',W)/t\to1$.

For the second inequality in \eqref{eq:price} all marginal
entropy differences are $o(t)$, hence also the log-size
difference by independence of the input letters. For the
first inequality, apply first the log-size inequalities
in both directions, and then the marginal inequalities
in both directions. Again all the rates agree up to $o(t)$.
In either case the argument of Lemma~\ref{lem:paths} gives
$\Delta=o(t)$. Theorem~\ref{th:finite} implies
$\dist(l z',W)=o(t)$, a contradiction. This proves the two
lower bounds.

\subsection{Nonnegative spectral points}

Take the semiring of finite nonnegative real three-tensors
up to separate coordinate permutations and deletion of
unused indices. Use direct sum, Kronecker product and
nonnegative border restriction, with the target smaller.
This is a Strassen preorder. Compatibility follows by
direct sums and products of approximations, the natural
order of the diagonal tensors follows from flattening
rank, and every nonzero tensor can produce one scalar
while finitely many scalars can produce any tensor.
A spectral point is a monotone unital semiring homomorphism
to $\R_{\ge0}$. For such a point $\phi$ put
$g_\phi=(\log\phi(A_i))_i$. These vectors are uniformly
bounded since $1\le\phi(A_i)\le e_{A_i}$.

By the upper bound, rounding the positive and negative
parts of large multiples of a vector in $W$ to integer
vectors gives $g_\phi\perp W$. Conversely, for each
integer $z$ with positive and negative products $S,T$ let
\[
              d_+(z)=\max(0,\sup_\phi(-g_\phi\cdot z)).
\]
For any strictly larger $(a/b)\log2$, with $a,b$ positive
integers, all spectral points order $T^b$ below
$\langle 2^a\rangle\otimes S^b$. Strassen duality in the
semiring form \cite[Corollary 2.4]{Zui} gives conversions
of powers in this direction with at most subexponential
additional copies. Take a common multiple in the two
directions, apply \eqref{eq:price}, divide by the power
and pass to the limit. This gives
$d_+(z)+d_+(-z)\ge c_1\dist(z,W)$. The bound extends by
homogeneity and continuity to all real $z$ using the uniform
bound on $g_\phi$. Consequently
\[
                \operatorname{span}_{\R}\{g_\phi\}=W^\perp.
\]
The same proof applies for exact nonnegative restriction.
These are global spectral points evaluated on the finite
list. The statement concerns their linear span in log
coordinates and does not assert that any individual
valuation defines a spectral point. This finishes
Theorem~\ref{th:price}.

\section{Equal dimensions and different bases}\label{s:examples}

The next family shows that simultaneous matching at full
dimension imposes a restriction beyond equality of the three
coordinate dimensions and the three natural Shannon rates.
Both triples of numbers agree throughout the family.

\begin{prop}\label{prop:examples}
For every finite list of distinct primes there exist positive
integers $A,c,L$, with $c>1$, and strongly separated integer
digit examples at bases $p^L$ for all the listed primes.
The two input dimensions are $A/L$, the difference set
dimension is $(2A-1)/L$, and the dimension of the difference
law for independent uniform inputs is $(2A-c)/L$.
No two systems admit a match on a full-dimensional set as
in Theorem~\ref{th:geo}, even in its forward version.
\end{prop}

\begin{proof}
For each $p$ set $\alpha_p=1-(p-1)/p^2$. Take $p$ integers
whose ordered nonzero differences are all distinct, for
instance distinct powers of two. Paired with itself this set
gives $p^2-p+1$ differences, one of multiplicity $p$ and
all others simple, with entropy $(2-1/p)\log p$. Paired
with a sufficiently large integer dilation of itself it
gives $p^2$ simple differences.

Choose $c>1$ large, congruent to one modulo every $p-1$,
such that $\alpha_p^{cp}<1/p$ for all $p$ on the list.
Choose a common $m>cp$ large enough that $1-cp/m>1/p$
for each $p$. There is a probability generating polynomial
$G_p$ of degree $m$ with coefficients in $\Z[1/p]$ and
\begin{equation}\label{eq:moment}
          G_p(1)=1,\qquad G_p'(1)=cp,\qquad
          G_p(\alpha_p)=1/p.
\end{equation}
First find a strictly positive real solution. Among
probabilities of mean $cp$, the point mass at $cp$ and
the law on $\{0,m\}$ give values on opposite sides at
$\alpha_p$. Mix a small amount of a full-support law
of this mean into each and interpolate. A signed solution
over $\Z[1/p]$ is
\[
     1+p(t-1)+\frac{(c-1)p^3}{p-1}(t-1)(t-\alpha_p).
\]
All real solutions differ from it by
$(t-1)^2(t-\alpha_p)$ times a polynomial of degree at most
$m-3$. Approximate the coefficients of the latter polynomial
in $\Z[1/p]$ to retain positivity.

Choose a common $b_0$ clearing the denominators to $p^{b_0}$.
Use $m$ digit positions and $p^{b_0}$ row tags. Each row
tag carries the entire product of the first digit set.
Give the column side $p^{b_0}$ tags as well. For exactly
$p^{b_0}[t^j]G_p$ of them use the original digit set at
the first $j$ positions and the dilated set at the other
positions. Give the two tags separate coordinates so their
difference encodes both. In this construction with vector
digits, each side has $p^A$ letters for $A=m+b_0$.
The output size and entropy are
\[
          p^{2A}G_p(\alpha_p)=p^{2A-1},\qquad
          (2A-G_p'(1)/p)\log p=(2A-c)\log p .
\]
Indeed, condition on the two publicly readable tags, then
the digit coordinates are independent.

Encode each vector as an integer using a positional base
large enough to preserve all equalities and inequalities
between difference labels. Finally choose $L$ large enough
for every system to have strong separation on all three
axes at base $p^L$. The dimensions follow by counting or
the law of large numbers. Each table has collisions.
Distinct prime bases cannot have a common power, so
Theorem~\ref{th:geo} gives the conclusion.
\end{proof}

\paragraph{Explicit parameters.}
For $p=2,3$ take $m=14$, $c=3$, $b_0=7$, $A=21$, $L=48$.
In order $j=0,\ldots,14$, the numbers of column tags are
\[
 \begin{array}{c|l}
 2 &(55,3,3,3,3,3,3,0,1,2,6,6,3,1,36)\\
 3 &3(201,19,3,5,7,2,6,3,2,3,6,74,7,49,342).
 \end{array}
\]
For $2$ use $\{0,1\},\{0,2\}$ with internal radix $4$,
and for $3$ use $\{0,1,3\},\{0,4,8\}$ with internal radix
$12$. Put the fourteen positions in the low digits and
use high parts $p^7a$ and $b'$ for tags $0\le a,b'<p^7$.
The low differences lie in $[-2,1]$ or $[-8,3]$, so each
can be read modulo the respective internal radix before
passing to the next digit. The diameter of the whole
difference alphabet is at most $p^{14}r^{14}-1<p^{48}/4$,
where $r=4,12$ respectively. In particular every axis has
strong separation.

For a separate integer check, let $n_j$ be the indicated
tag counts. The coefficient of $t^i$ in
\[
                  p^7\sum_{j=0}^{14}
                    n_j(p^2-p+t)^j p^{2(14-j)}
\]
counts output letters of multiplicity $p^i$. At $1,p,p^2$
this polynomial gives the output size, the edge count and
the numerator in \eqref{eq:collision}. For the two examples
the resulting values of $J_F$ are
$100018739/1048576$ and $796432350593/1162261467$.
The dimensions on the inputs, output set and natural output
law are respectively $7/16,7/16,41/48,13/16$.

\subsection{Only two directional controls at base seven}\label{s:seven}

We record an explicit estimate that dispenses with any
uniform control on the second input. In this paragraph use
$\widetilde U=\{0,2,4\}$ on the source side, $U=\{0,1,4\}$
on the target side, and $V=\{0,-1,-2\}$ on both. Use $T,S$
for their respective difference tables. The target output
digit reveals whether the row is in $\{0,1\}$ or $\{4\}$.
This turns a match into a problem of predicting a common
label from correlated data, related to \cite{BM}.

\begin{prop}\label{prop:seven}
Relate any triples $(x,y,z)$ of the source graph to triples
$(x',y',z')$ of the target graph at base seven. Suppose that
any two members of the relation satisfy
\[
 |x_1-x_2|\le C|x'_1-x'_2|^\alpha,\qquad
 |z'_1-z'_2|\le C|z_1-z_2|^\alpha,\qquad 0<\alpha\le1 .
\]
Write $E$ for the source projection of this relation. Then
\[
       \du E\le \frac{\log9}{\log7}
                  -\frac{1}{48\log7}+\frac{31}{30}(1-\alpha).
\]
At the word level, after any three partial bijections the
common fraction at depth $n$ is at most $\exp(-n/48)$.
\end{prop}

\begin{proof}
Let $Qf=\E(f(X)\mid Z)$ in the source under uniform inputs.
Use the marginal probability norms. Direct counting gives
\[
 Q^*Q=\frac16\begin{pmatrix}
       5&1&0\\1&4&1\\0&1&5
       \end{pmatrix}.
\]
The largest eigenvalue off constants is $5/6$. We use
$\|Qf\|_2\le\|f\|_p$ for $p=15/8$. Indeed put
$g=f-\E f$. The elementary convexity inequality
\[
        \|f\|_p^2\ge(\E f)^2+(p-1)\|g\|_p^2
\]
is the scalar case of \cite{RXu}. For completeness one
can take $f>0$ by positivity and approximation. Differentiate
$\|\E f+tg\|_p^2$ twice on $[0,1]$. With $u=\E f+tg$ the
second derivative is at least
$2(p-1)\|u\|_p^{2-p}\E(u^{p-2}g^2)\ge2(p-1)\|g\|_p^2$
by H\"older. The first derivative at zero vanishes.
Since $g$ has mean zero on three points,
$\|g\|_\infty\le\sqrt2\|g\|_2$. Bounding the high power
in $|g|^2=|g|^{2-p}|g|^p$ gives
$\|g\|_p^2\ge2^{-1/15}\|g\|_2^2$.
Now $(7/8)2^{-1/15}>5/6$ since $21^{15}>2\cdot20^{15}$.
The bound tensorizes by Minkowski, using
$\|u\|_{L^2_z L^p_x}\le\|u\|_{L^p_x L^2_z}$
between successive applications of the single-letter bound.

For each binary word $\tau$ of length $n$ describing target
row classes, let $B_\tau$ be the set of source row words
that can occur paired to a target row of this class. If
$k$ letters of $\tau$ ask for the two-element class, then
\[
          |B_\tau|\le A\,2^k .
\]
For each source output word $z$ let $L(z)$ be the list of
possible target classes read from target output words, with
$|L(z)|\le B$. In the partial bijection problem $A=B=1$.
For the relation of real triples take all compatible
addresses. Each target row prefix restricts the source
row to an interval of length $O(7^{-\alpha n})$ and each
source output prefix restricts the target output similarly.
Integer prefix cells, even at a shared endpoint, then give
$A,B\ll 7^{(1-\alpha)n}$. A compatible target output
word always yields the right class for its paired row.

Under the source product law the desired fraction of
word pairs is bounded, by Cauchy--Schwarz, by
\begin{align*}
 \E\sum_{\tau\in L(Z^n)} Q^{\otimes n}\ind_{B_\tau}(Z^n)
 &\le B^{1/2}\left(\sum_\tau
       \|Q^{\otimes n}\ind_{B_\tau}\|_2^2\right)^{1/2}\\
 &\le B^{1/2} A^{8/15}
  \left((2/3)^{16/15}+(1/3)^{16/15}\right)^{n/2}.
\end{align*}
The two summands in parentheses are less than $649/1000$
and $310/1000$ respectively, by taking fifteenth powers.
Also $-\log(1-41/1000)>1/24$ by the first two terms of
the series. This proves the word estimate. Every source
prefix pair covers a set of diameter $O(7^{-n})$, giving
the asserted dimension bound. The sets $B_\tau$ were
allowed to overlap, and no map on the second coordinate
was required.
\end{proof}

\section{Scope of the formal checks}\label{s:formal}
\noindent\href{https://github.com/AxelHu/lean-formalizations/tree/9e05bfa8ef8d61709523047bea3ffacd8e6ad04e/difference-rigidity}{Lean proofs and reproduction guide}\quad\textperiodcentered\quad\href{https://github.com/AxelHu/lean-formalizations/blob/9e05bfa8ef8d61709523047bea3ffacd8e6ad04e/difference-rigidity/Lean/DifferenceRigidityStatement.lean}{Formal statements}\par

Several finite and algebraic steps have accompanying Lean proofs.
For integer digits with the first alphabet already aligned,
the posterior walk statistics for all tests recover the
other alphabet up to a difference-table isomorphism, allowing
disconnected components. The polynomial channel argument
takes the semigroup identities, the product on pairs and
the consistency obtained by pinning an arm. It proves the
fourth-corner step and simultaneous realization of all
decoded classes. For variable finite menus the
signed correction, concatenation with idle steps and
inclusion-exclusion turn product observation laws for the
specified schedules into the full product law of the hidden
answers.

In the linear estimate the formal proofs include the mixture
covariance identity, its summed squared-error bound and
propagation of input error through a step. The finite Taylor
test is proved for a ring of grouped coefficients, assuming
finite convolution at each index, the Euler derivation,
invertible $Q_o$ and $Q_o\mathcal D\ell_o=\mathcal D Q_o$
for the logarithms. One unit of degree in
Section~\ref{s:cutoff} can cost at most $-\log\lambda_*$
in the formal weight bound.

The experimental design and its entropy estimates, the
analytic passage to irreducible factors, the verification
that the projected walks supply the required schedules,
the entropy linearization, the realization of the grouped
series, and the arithmetic, tensor and metric arguments
are proved on paper. The formal checks do not amount to an end-to-end
formalization of the three main theorems.

\end{document}